%% file: main.tex
\documentclass[11pt]{article}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{tikz}
\usepackage{hyperref}
\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\input{_0_vars}
\input{_1_maths}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\begin{document}

\date{December 6, 2026} 
\title{\paperTitle}
\author{\paperAuthor}
\maketitle
\begin{abstract}
\input{00_abstract}
\end{abstract}

\newpage
\input{_2_body}

\section*{Acknowledgements and AI Disclosure}
The authors would like to thank Mika G{\"o}{\"o}s, Brayden Letwin, Victor Reis, Thatchaphol Saranurak and Lichen Zhang for very helpful discussions. Part of the work was done while the first author was visiting Microsoft Research and hosted by Victor Reis.

The authors began working on this question in late July 2026, when the first author started investigating the lower and upper bounds in parallel. The lower bound was established in August 2026 \cite{song26}. The proof was developed with assistance from GPT-6 Astra, under the authors’ guidance. The high level mathematical idea was provided by the authors. AI tools also assisted with writing the paper and checking the proof. All of the proofs have been carefully rewritten by the authors. The authors take full responsibility for the correctness of the paper.

\bibliographystyle{alpha}
\bibliography{ref}

\end{document}

%% file: _0_vars.tex
\newcommand{\paperTitle}{Communication is Bounded by Cubic Root of Rank}
\newcommand{\paperAuthor}{Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}.} \\ Independent Researcher \and Xinzhi Zhang\thanks{\texttt{xinzhizhang@microsoft.com}.}\\ Microsoft Research}

%% file: _1_maths.tex
\DeclareMathOperator{\rank}{rank}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Dcc}{\mathrm{CC}^{\mathrm{det}}}
\providecommand{\1}{\mathbf 1}
\renewcommand{\d}{\mathrm{d}}

\newcounter{lemmapart}
\renewcommand{\thelemmapart}{\alph{lemmapart}}
\makeatletter
\newcommand{\lemmapart}[1]{
  \stepcounter{lemmapart}
  \item[\textup{(\thelemmapart)}]
  \phantomsection\protected@edef\@currentlabel{\thelemmapart}\label{#1}}
\makeatother

%% file: 00_abstract.tex
We prove that every total Boolean function on finite input sets whose communication matrix has real rank $r\ge1$ can be computed by a deterministic communication protocol using $O(r^{1/3}\log^7(2r))$ bits. 

%% file: _2_body.tex
\input{01_intro}

\input{10_preli}

\input{20_proof}

%% file: 01_intro.tex
\section{Introduction}

The log-rank conjecture, proposed by Lov\'asz and Saks~\cite{ls88,ls93} in 1988, asks whether every total Boolean function admits a deterministic communication protocol whose complexity is polylogarithmic in the rank of its communication matrix. More formally, for a total Boolean function $f:X\times Y\to\{0,1\}$ on finite input sets, let $M=(f(x,y))_{x\in X,y\in Y}$ be its communication matrix, let $r\ge1$ be its real rank, and write $\Dcc(f)=\Dcc(M)$ for its deterministic communication complexity. The conjecture predicts that
\[
\Dcc(f)\le (\log(2r))^{O(1)}.
\]

The relationship between matrix rank and communication complexity was already studied before the conjecture was formulated.
Mehlhorn and Schmidt~\cite{ms82} showed that $\log_2 r\le\Dcc(M)\le r+1$.
For the adjacency matrix $A_G$ of a simple graph $G$, the vertices whose diagonal entries reach the same leaf of a protocol form an independent set, since each leaf defines a monochromatic rectangle.
Thus $\Dcc(A_G)\ge\log_2\chi(G)$.
Alon and Seymour~\cite{as89} constructed a graph with $\chi(G)>\rank(A_G)$, and Razborov~\cite{raz92} constructed a family of graphs with $\chi(G)=\Omega(\rank(A_G)^{4/3})$.

Raz and Spieker~\cite{rs95} obtained the first superlogarithmic lower bound on $\Dcc(M)$ in terms of $r$.
Nisan and Wigderson~\cite{nw95} constructed matrices with $\Dcc(M)=\Omega((\log r)^{\log_2 3})$ and reported Kushilevitz's improvement of the exponent to $\log_3 6$.
G\"o\"os, Pitassi, and Watson~\cite{gpw18} improved the lower bound to $\Omega((\log r)^2/(\log\log r)^2)$.
Song~\cite{song26} removed one factor of $\log\log r$ from the denominator, and Pabbaraju~\cite{pab26} obtained the quadratic lower bound $\Omega((\log r)^2)$.

On the upper-bound side, Kotlov and Lov\'asz~\cite{kl96} and Kotlov~\cite{kot97} used graph-theoretic arguments to improve the coefficient of $r$ in the linear bound.
Ben-Sasson, Lovett, and Ron-Zewi~\cite{bslrz14} derived an $O(r/\log r)$ upper bound from the polynomial Freiman--Ruzsa conjecture over $\mathbb{F}_2$.
Gowers, Green, Manners, and Tao~\cite{ggmt25} subsequently proved this conjecture.

A central approach to upper bounds for the log-rank conjecture is to find large monochromatic rectangles in low-rank matrices. Lovett~\cite{lov16} proved the upper bound $O(\sqrt r\log r)$ by combining discrepancy estimates with the structure of low-rank matrices. His argument amplifies a discrepancy bound to find a large nearly monochromatic rectangle, and then uses low rank to extract a monochromatic subrectangle. The reduction of Nisan and Wigderson~\cite{nw95} converts this rectangle bound into a deterministic protocol. Sudakov and Tomon~\cite{st25} subsequently removed the logarithmic factor, obtaining $O(\sqrt r)$. They proved a density-sensitive discrepancy estimate through a semidefinite relaxation and spectral analysis. Their density-sensitive estimate reduces the cost of successive density reductions as the matrix becomes sparse, yielding a monochromatic rectangle of relative size $2^{-O(\sqrt r)}$. Cogentic (Google Research)~\cite{cog26} obtained the bound $O(r^{1/2-5\cdot10^{-6}})$ by optimizing a potential over product distributions.

\subsection{Our results}

We state our main result as follows.
\begin{theorem}[Main result, informal version of Theorem~\ref{thm:cube_root_communication}]\label{thm:informal_cube_root}
Every finite total Boolean matrix of real rank $r\ge1$ has deterministic communication complexity $O(r^{1/3}\log^7(2r))$.
\end{theorem}

{\bf Organization of the paper.}
Section~\ref{sec:preliminaries} introduces our notation and reviews the concept of deterministic communication protocols, relative entropy, and mutual information.
Section~\ref{sec:cube_root_interpolation} proves Theorem~\ref{thm:informal_cube_root} by finding a large monochromatic rectangle under every product distribution and using this bound to construct a deterministic protocol.

\begin{table}[!ht]
\centering 
\begin{tabular}{|l|l|l|l|}
\hline
Year & Authors & Reference & Upper bound \\
\hline
1982 & Mehlhorn and Schmidt & \cite{ms82} & $r+1$ \\
1988 & Lov\'asz and Saks & \cite{ls88,ls93} & Conjectured $(\log r)^{O(1)}$ \\
1995 & Nisan and Wigderson & \cite{nw95} & $O(\log^2 r+\sum_i\alpha(\lceil r/2^i\rceil))$ \\
1996 & Kotlov and Lov\'asz & \cite{kl96} & $r/2+O(1)$ \\
1997 & Kotlov & \cite{kot97} & $\log_2(4/3)r+O(1)$ \\
2014 & Ben-Sasson, Lovett, and Ron-Zewi & \cite{bslrz14,ggmt25} & $O(r/\log r)$ \\
2016 & Lovett & \cite{lov16} & $O(\sqrt r\log r)$ \\
2025 & Sudakov and Tomon & \cite{st25} & $O(\sqrt r)$ \\
2026 &  Google Research & \cite{cog26} & $O(r^{1/2-5\cdot10^{-6}})$ \\
2026 & This paper & Theorem~\ref{thm:informal_cube_root} & $O(r^{1/3}\log^7(2r))$ \\
\hline
\end{tabular}
\caption{Overview of the upper-bound results for the deterministic communication complexity.}
\label{tab:upper_history}
\end{table}

\begin{table}[!ht]
\centering 
\begin{tabular}{|l|l|l|l|}
\hline
Year & Authors & Reference & Lower bound \\
\hline
1982 & Mehlhorn and Schmidt & \cite{ms82} & $\Dcc(M)\ge\log_2 r$ \\
1989 & Alon and Seymour & \cite{as89} & $\chi(G)=32$, $\rank(A_G)=29$ \\
1992 & Razborov & \cite{raz92} & $(4/3)\log_2 r-O(1)$ \\
1995 & Raz and Spieker & \cite{rs95} & $\Omega(\log r\log\log\log r)$ \\
1995 & Nisan and Wigderson & \cite{nw95} & $\Omega((\log r)^{\log_2 3})$ \\
1995 & Kushilevitz & \cite{nw95} & $\Omega((\log r)^{\log_3 6})$ \\
2018 & G\"o\"os, Pitassi, and Watson & \cite{gpw18} & $\Omega((\log r)^2/(\log\log r)^2)$ \\ 
2026 & Song & \cite{song26} & $\Omega((\log r)^2/\log\log r)$ \\
2026 & G\"o\"os & \cite{g26} & $\Omega((\log r)^2)$ \\
2026 & Pabbaraju & \cite{pab26} & $\Omega((\log r)^2)$ \\
\hline
\end{tabular}
\caption{Overview of the lower-bound results for the deterministic communication complexity}
\label{tab:lower_history}
\end{table}

%% file: 10_preli.tex
\section{Preliminaries}\label{sec:preliminaries}

\subsection{Notation and communication complexity}

We introduce notation and basic definitions.

\paragraph{Matrix and tensor notation.}
For nonnegative quantities $a,b$, the relation $a\lesssim b$ means $a\le Cb$ for an absolute constant $C>0$.
For a real matrix or a bounded finite-rank operator between real Hilbert spaces, $A^*$ denotes the adjoint (the transpose for matrices). The Hilbert--Schmidt norm is $\|A\|_{\HS}^2:=\tr[A^*A]=\sum_j\|Ae_j\|^2$, where $(e_j)$ is an orthonormal basis of the domain. The operator norm is $\|A\|_{\op}:=\sup_{\|v\|=1}\|Av\|$, and the nuclear norm $\|A\|_*$ is the sum of the singular values. For real symmetric matrices $A,B$ of the same size, $A\preceq B$ means that $B-A$ is positive semidefinite. The positive part $A_+$ replaces the negative eigenvalues of $A$ by zero. Quadratic-form variance bounds are quantified over all real symmetric coefficient matrices of the matching size.
Tensor spaces carry the inner product induced by the inner products on the factors. Entrywise products, powers, and exponentials apply the corresponding scalar operation to each matrix entry.

\paragraph{Communication matrices and protocols.}
Let $X,Y$ be finite nonempty sets and let $f:X\times Y\to\{0,1\}$ be a total Boolean function. Its communication matrix is $M=(f(x,y))_{x\in X,y\in Y}$, and its rank is $\rank M$ over $\R$. We identify $f$ with $M$. The associated sign matrix is $S:=2M-\1\in\{-1,1\}^{X\times Y}$, where $\1$ denotes the all-ones matrix.
A rectangle is a set $R=A\times B$ with $A\subseteq X$ and $B\subseteq Y$; the corresponding submatrix is denoted by $M[A,B]$. The rectangle is monochromatic if $M$ is constant on $R$.
A deterministic communication protocol is a finite rooted binary tree. Each internal node specifies a speaker and a bit determined by that speaker's input; each leaf specifies an output in $\{0,1\}$. The protocol computes $M$ if every input $(x,y)$ reaches a leaf labeled $M(x,y)$, which both parties output. Its cost is the maximum number of bits sent on any input. The deterministic communication complexity $\Dcc(M)$ is the minimum cost of a protocol computing $M$.

\subsection{Probability and information}

\paragraph{Probability distributions and relative entropy.}
For a probability distribution $\lambda$ on a finite set $\Omega$, its support is $\operatorname{supp}\lambda:=\{\omega\in\Omega:\lambda(\omega)>0\}$. The distribution is positive if this support equals $\Omega$. We use \emph{law} and \emph{distribution} interchangeably.
A product distribution on $X\times Y$ has the form $\mu=\mu_X\otimes\mu_Y$, where $\mu_X,\mu_Y$ are distributions on $X,Y$, respectively. A rectangle $R=A\times B$ has mass $\mu(R)=\mu_X(A)\mu_Y(B)$.
For distributions $\rho,\pi$ on the same finite set, the relative entropy is
\[
 \KL(\rho\Vert\pi):=\sum_{\omega:\rho(\omega)>0}\rho(\omega)\log\frac{\rho(\omega)}{\pi(\omega)}.
\]
The value is $+\infty$ if $\operatorname{supp}\rho\nsubseteq\operatorname{supp}\pi$. All logarithms are natural unless a base is specified.
For $a\ge0$, a distribution $\lambda$ has log-likelihood bound $a$ relative to $\pi$ if $\lambda(\omega)\le e^a\pi(\omega)$ for every $\omega$. Marginal log-likelihood bounds for product distributions impose this inequality separately on the two pairs of marginals.

\paragraph{Stochastic observations and mutual information.}
Let $Y$ take values in a finite set $\mathcal Y$ with distribution $p_Y$. A finite observation of $Y$ is the output random variable $Z$ of a stochastic channel $K$ from $\mathcal Y$ to a finite set $\mathcal Z$: the numbers $K(z\mid y)\ge0$ satisfy $\sum_{z\in\mathcal Z}K(z\mid y)=1$, and
\[
 p_{YZ}(y,z)=p_Y(y)K(z\mid y),\qquad
 p_{Y\mid Z=z}(y)=\frac{p_{YZ}(y,z)}{p_Z(z)}\quad\text{if }p_Z(z)>0.
\]
Here $p_{YZ}$ is the joint distribution, $p_Z$ is the marginal distribution of $Z$, and $p_{Y\mid Z=z}$ is the posterior distribution of $Y$ given $Z=z$.
Entropy and conditional entropy are
$\mathsf H(Y):=-\E[\log p_Y(Y)]$ and
$\mathsf H(Y\mid Z):=-\E[\log p_{Y\mid Z}(Y\mid Z)]$.
For finite jointly distributed random variables $Y,Z,W$, mutual information and conditional mutual information are
\[
 I(Y;Z):=\E_Z[\KL(p_{Y\mid Z}\Vert p_Y)],\qquad
 I(Y;Z\mid W):=\E_W[\KL(p_{YZ\mid W}\Vert p_{Y\mid W}\otimes p_{Z\mid W})].
\]
Conditional distributions in these expectations are evaluated only at conditioning values of positive probability.
For a function $v:\mathcal Y\to\mathcal H$ into a real Hilbert space, let $v_Y:=v(Y)$. Its conditional covariance is
\[
 \operatorname{Cov}(v_Y\mid Z)
 :=\E[(v_Y-\E[v_Y\mid Z])(v_Y-\E[v_Y\mid Z])^*\mid Z].
\]
The averaged posterior covariance is $\E_Z[\operatorname{Cov}(v_Y\mid Z)]$.

\begin{lemma}[Relative entropy and information]\label{lem:relative_entropy}
All random variables below take values in finite sets.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\setcounter{lemmapart}{0}
\lemmapart{part:relative_entropy:data_processing}
Relative entropy is nonnegative and cannot increase under a map of the sample space.
\lemmapart{part:relative_entropy:divergence_chain}
For joint laws $\rho_{XY},\pi_{XY}$ with finite divergence, relative entropy satisfies the chain rule
\[
 \KL(\rho_{XY}\Vert\pi_{XY})
 =\KL(\rho_X\Vert\pi_X)
 +\E_{x\sim\rho_X}[\KL(\rho_{Y\mid x}\Vert\pi_{Y\mid x})].
\]
\lemmapart{part:relative_entropy:product}
For jointly distributed $Y,Z$ and laws $\alpha,\beta$ on the ranges of $Y,Z$, respectively, the following decomposition holds whenever the divergences are finite:
\[
 \KL(p_{YZ}\Vert\alpha\otimes\beta)
 =I(Y;Z)+\KL(p_Y\Vert\alpha)+\KL(p_Z\Vert\beta).
\]
\lemmapart{part:relative_entropy:entropy}
For jointly distributed $Y,Z$, mutual information and entropy satisfy
\[
 0\le I(Y;Z)=\mathsf H(Y)-\mathsf H(Y\mid Z)
 \le\mathsf H(Y)\le\log|\operatorname{supp}p_Y|.
\]
\lemmapart{part:relative_entropy:information_chain}
For jointly distributed $Y,Z,W$, mutual information satisfies the chain rule
\[
 I(Y;Z,W)=I(Y;Z)+I(Y;W\mid Z).
\]
\lemmapart{part:relative_entropy:binary}
For jointly distributed $Y,Z,B$, if $B$ takes at most two values, then
$I(Y;Z,B)\le I(Y;Z)+\log2$.
\end{itemize}
\end{lemma}
\begin{proof}
\textbf{Proof of Part (a).}
For laws $\rho,\pi$ with finite divergence, let $\phi(t):=t\log t$ for $t>0$ and $\phi(0):=0$. Then
\[
 \KL(\rho\Vert\pi)
 =\sum_{\omega:\pi(\omega)>0}\pi(\omega)
       \phi(\frac{\rho(\omega)}{\pi(\omega)})
 \ge\phi(\sum_\omega\rho(\omega))=0,
\]
where the first step follows from the definition of relative entropy, the second step follows from Jensen's inequality for the convex function $\phi$, and the third step follows from $\sum_\omega\rho(\omega)=1$ and $\phi(1)=0$.
For a map of the sample space, apply the same inequality within each
fiber, using the conditional weights of $\pi$ on that fiber.
The sum of the resulting inequalities bounds the divergence of the
image laws by $\KL(\rho\Vert\pi)$. If the original divergence is
infinite, both assertions are immediate.

\textbf{Proof of Part (b).}
For each $(x,y)$ of positive $\rho_{XY}$-mass, factor the likelihood ratio as
\[
 \log\frac{\rho_{XY}(x,y)}{\pi_{XY}(x,y)}
 =\log\frac{\rho_X(x)}{\pi_X(x)}
  +\log\frac{\rho_{Y\mid X=x}(y)}{\pi_{Y\mid X=x}(y)}.
\]
Taking expectation under $\rho_{XY}$ proves the divergence chain rule.

\textbf{Proof of Part (c).}
For each $(y,z)$ of positive $p_{YZ}$-mass, we have
\[
 \log\frac{p_{YZ}(y,z)}{\alpha(y)\beta(z)}
 =\log\frac{p_{YZ}(y,z)}{p_Y(y)p_Z(z)}
  +\log\frac{p_Y(y)}{\alpha(y)}
  +\log\frac{p_Z(z)}{\beta(z)}.
\]
Taking expectation under $p_{YZ}$ gives the three terms in the conclusion.

\textbf{Proof of Part (d).}
We have
\[
 I(Y;Z)=\E[\log p_{Y\mid Z}(Y\mid Z)-\log p_Y(Y)]
 =\mathsf H(Y)-\mathsf H(Y\mid Z),
\]
where the first step follows from the definition of mutual information and the second step follows from the definitions of entropy and conditional entropy.
Part (a) gives $I(Y;Z)\ge0$.
Since conditional probabilities are at most one, $\mathsf H(Y\mid Z)\ge0$.
For the uniform law $u$ on $\operatorname{supp}p_Y$, we also have
$\KL(p_Y\Vert u)=\log|\operatorname{supp}p_Y|-\mathsf H(Y)\ge0$, where the first step follows from the definition of relative entropy and the uniformity of $u$, and the second step follows from Part~(a).

\textbf{Proof of Part (e).}
Applying the entropy identity from Part (d)
under each conditional law given $Z$ gives
$I(Y;W\mid Z)=\mathsf H(Y\mid Z)-\mathsf H(Y\mid Z,W)$.
Therefore
\[
 \begin{aligned}
 I(Y;Z,W)
 &=\mathsf H(Y)-\mathsf H(Y\mid Z,W)\\
 &=[\mathsf H(Y)-\mathsf H(Y\mid Z)]
   +[\mathsf H(Y\mid Z)-\mathsf H(Y\mid Z,W)]\\
 &=I(Y;Z)+\mathsf H(Y\mid Z)-\mathsf H(Y\mid Z,W)\\
 &=I(Y;Z)+I(Y;W\mid Z),
 \end{aligned}
\]
where the first step follows from Part~(d) with $(Z,W)$ as the observation,
the second step follows from adding and subtracting $\mathsf H(Y\mid Z)$,
the third step follows from Part~(d) applied to $I(Y;Z)$,
and the fourth step follows from the conditional entropy identity above.

\textbf{Proof of Part (f).}
We have
 \begin{align*}
 I(Y;Z,B)-I(Y;Z)
 =I(Y;B\mid Z)=I(B;Y\mid Z)\le\mathsf H(B\mid Z)\le\log2,
 \end{align*}
where the first step follows from Part~(e),
the second step follows from the symmetry of conditional mutual information,
the third step follows from Part~(d) under each conditional law given $Z$,
and the fourth step follows from the alphabet bound in Part~(d), since $B$ takes at most two values.
\end{proof}

%% file: 20_proof.tex
\section{Proof of the deterministic communication bound}\label{sec:cube_root_interpolation}

In this section, we give the proof of the deterministic communication bound. We present the formal version of Theorem~\ref{thm:informal_cube_root} as follows.

\begin{theorem}[Main result, formal version of Theorem~\ref{thm:informal_cube_root}]\label{thm:cube_root_communication}
Let $M$ be a finite total Boolean matrix of real rank $r\ge1$.
For an absolute constant $C>0$, put
\[
 f(r):=Cr^{1/3}\log^7(2r).
\]
Then $\Dcc(M)\le f(r)$. For each product probability law
$\pi_0$ there is a monochromatic rectangle of mass at least
$\exp(-f(r))$ under $\pi_0$.
\end{theorem}

\subsection{Preparation of the row and column marginal laws}
  
The following lemma constructs a marginal distribution with a bounded likelihood ratio, controls quadratic-form variances, and bounds the growth of second moments in terms of relative entropy under changes of measure.

\begin{lemma}[A regular marginal law on the rows or columns of a sign matrix]\label{lem:cube_root_prep}
Let $n$ be sufficiently large, $k:=10^4 n^{1/3}$ and $V:=n/k$.
Let $S:X\times Y\to\{-1,1\}$ have real rank at most $n+1$, with $X,Y$
finite and nonempty. Fix either margin $\Omega\in\{X,Y\}$ and a probability
law $\pi$ on it. There is a law $\lambda$ on $\Omega$ satisfying the
following properties. Set $E:=\operatorname{supp}\lambda$.
In Parts (\ref{part:cube_root_prep:evaluation})--(\ref{part:cube_root_prep:stability}), for each integer $m\ge1$, let $e_1,\ldots,e_m$ be any real functions
on $E$ in the span of the functions obtained from $S$ by fixing the
opposite input. Write $e(i):=(e_1(i),\ldots,e_m(i))^*$ and assume
$\E_\lambda[ee^*]=I_m$.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\setcounter{lemmapart}{0}
\lemmapart{part:cube_root_prep:likelihood} The log-likelihood bound of $\lambda$ relative to $\pi$ is
$O(k\log(2n))$.
\lemmapart{part:cube_root_prep:evaluation} For every $i\in E$, the evaluation vector satisfies $\|e(i)\|\le n^{10}$.
\lemmapart{part:cube_root_prep:variance} For every real symmetric $m\times m$ matrix $A$, the quadratic-form variance satisfies
$\Var_\lambda(e^*Ae)\le4V\|A\|_{\HS}^2$.
\lemmapart{part:cube_root_prep:stability} For every probability law $\rho$ on $E$, the following second-moment bound holds:
$\tr[(\E_\rho[ee^*]-2I)_+]\lesssim V\KL(\rho\Vert\lambda)$.
\end{itemize}
\end{lemma}
\begin{proof}
\textbf{Construction of the marginal law.}
Choose at most $n+1$ coordinates such that the coordinate projection
is injective on the span of the sign vectors. Let
$\epsilon:=n^{-100}$ and $\ell:=\log(2n+2)$.
For a nonempty subset $E\subseteq\operatorname{supp}\pi$, let $d$ be the
dimension of the span of the projected vectors indexed by $E$.
The integer span has a lattice basis: project onto a nonzero coordinate,
choose a preimage of the positive generator of the image in $\mathbb Z$,
and apply induction to the kernel in one fewer coordinate.
The same induction gives real linear independence of this basis.
Write $v_i$ for the lattice coordinates of the vector indexed by $i\in E$.
Let $A_E$ maximize the determinant of the second moment over probability
laws on $E$, define $z_i:=A_E^{-1/2}v_i$, and set
\begin{align*}
 \Phi(E)&:=\log\det(d A_E)+6d\ell,\\
 V_E(\lambda)&:=\log\det(I+\epsilon^{-1}\E_\lambda[z_i z_i^*]),\\
 \mathcal V_E(\lambda)&:=V_E(\lambda)+2\Phi(E).
\end{align*}
A change of lattice basis has determinant of absolute value one
and changes the normalized vectors by an orthogonal map.
For positive definite matrices $A\preceq B$, diagonalizing
$C:=A^{-1/2}BA^{-1/2}\succeq I$ gives $C^{-1}\preceq I$;
conjugation by $A^{-1/2}$ gives $B^{-1}\preceq A^{-1}$.
For arbitrary positive definite $A,B$, apply $\log u\le u-1$
to the eigenvalues of $C:=A^{-1/2}BA^{-1/2}$ to obtain
\[
 \log\det(B)-\log\det(A)
 \le\tr[A^{-1}(B-A)].
\]
For each $i\in E$, maximality of $\det(A_E)$ implies that the
right derivative of $\log\det((1-t)A_E+t v_iv_i^*)$ at $t=0$ is
$\|z_i\|^2-d\le0$. Strict concavity of the log determinant implies
that the maximizing second-moment matrix $A_E$ is unique.

The potential satisfies $0\le\Phi(E)\le8d\ell$.
For the lower bound, uniform weights on $d$ linearly independent
lattice vectors give a second moment of determinant at least $d^{-d}$.
For the upper bound, project the original sign vectors onto $d$
coordinates that are independent on the span. The projected lattice
basis has nonzero integer determinant, so the absolute determinant
of any $d$ vectors in lattice coordinates is at most $d^{d/2}$.
For $d$ independent draws from a maximizing law, the expected squared
determinant equals $d!\det(A_E)$, giving the upper bound.

For nonempty $E'\subseteq E$, let $w:=d-l$ be the dimension of the span
of the vectors indexed by $E'$. Let $C$ be the moment of a maximizing
law for $E'$, in the normalized coordinates associated with $E$.
Write $\det_+(C)$ for the product of the positive eigenvalues of $C$.
Extend a lattice basis for $E'$ by $l$ vectors indexed by $E$ to a basis of
the span associated with $E$. In the lattice coordinates of $E$, the absolute
determinant of this basis is at least one by integrality.
Let $T$ contain the lattice basis vectors for $E'$ in the normalized
coordinates of $E$. Orthogonal projection of the $l$ additional vectors,
each of squared norm at most $d$, gives
$\det(T^*T)d^l\ge1/\det(A_E)$.
Since $\det_+(C)=\det(T^*T)\det(A_{E'})$, we obtain
\begin{equation}\label{eq:cube_root_drop}
 \Phi(E)-\Phi(E')\ge6l\ell+w\log(d/w)-\log\det_+(C) .
\end{equation}
Since $\tr[C]\le d$, the right-hand side of
Eq.~\eqref{eq:cube_root_drop} is at least
$6l\ell-l+\sum_{c>0}(c-1-\log c)$, where the sum runs over the
positive eigenvalues of $C$, counted with multiplicity.

Minimize $\KL(\lambda\Vert\pi)+\mathcal V_E(\lambda)/V$ over
nonempty subsets $E\subseteq\operatorname{supp}\pi$ and laws $\lambda$
supported in $E$, allowing zero weights. A minimum exists because
there are finitely many such subsets and the objective is continuous
on each probability simplex.

\textbf{Proof of Part (a).}
Comparison with $\pi$, using the bounds
on $\Phi$ and $V_E\le d\log(1+d/\epsilon)$, gives
$\KL(\lambda\Vert\pi)=O(k\log(2n))$.
For fixed $E$, perturb two positive weights by
$\lambda_i\mapsto\lambda_i+t$ and $\lambda_j\mapsto\lambda_j-t$.
The derivative of the objective at $t=0$ vanishes, so
$\log(\lambda_i/\pi_i)+l_i/V=c$ at every positive weight, where
$l_i:=z_i^*(B+\epsilon I)^{-1}z_i$, $B:=\E_\lambda[zz^*]$, and $c$
is independent of $i$.
Averaging this identity yields
$c=\KL(\lambda\Vert\pi)+\E_\lambda[l_i]/V$.
The inequalities $l_i\ge0$ and $\E_\lambda[l_i]\le d$ therefore imply
the stated log-likelihood bound.

\textbf{Proof of Part (b).}
Suppose $B$ has $h\ge1$ eigenvalues below $n^{-16}$, and let $P$
be the spectral projection onto the corresponding eigenspaces.
Define $E':=\{i\in E:\|Pz_i\|^2\le n^{-2}\}$,
$\delta:=\lambda(E\setminus E')\le h n^{-14}$, and
$\lambda':=\lambda(\cdot\mid E')$. The increase in divergence is at most
$O(\delta(1+\KL(\lambda\Vert\pi))+\delta\log(1/\delta))=o(1/V)$,
and is zero when $\delta=0$. Grouping the removed atoms bounds the
removed contribution to $\KL(\lambda\Vert\pi)$ below by
$\delta\log\delta$. Conditioning divides the contribution from $E'$
by $1-\delta$ and adds $-\log(1-\delta)$.
Let $B':=\E_{\lambda'}[zz^*]$ in the normalized coordinates associated
with $E$. Let $C$ be the maximizing moment used in
Eq.~\eqref{eq:cube_root_drop}, and let $P_0$ project onto $\ker C$.
Changing coordinates on the span associated with $E'$ gives
\[
 V_{E'}(\lambda')-V_E(\lambda)
 =\log\frac{\det(B'+\epsilon(C+P_0))}{\det(B+\epsilon I)}
 -\log\det_+(C) .
\]
To verify the identity, let $B_0'$ be the moment of $\lambda'$ in
the lattice basis of $E'$. Then $B'=TB_0'T^*$ and $C=TA_{E'}T^*$, so
\[
 \det(B'+\epsilon(C+P_0))
 =\epsilon^l\det(T^*T)\det(B_0'+\epsilon A_{E'}).
\]
Dividing by $\det_+(C)$ gives
$\epsilon^l\det(B_0'+\epsilon A_{E'})/\det(A_{E'})$.
Since $B'\preceq(1+2\delta)B$ and $C+P_0\preceq d I$, we have
\begin{equation}\label{eq:cube_root_determinant_ratio_bound}
 \log\frac{\det(B'+\epsilon(C+P_0))}{\det(B+\epsilon I)}
 \le\sum_{j=1}^d\log\frac{(1+2\delta)\beta_j+d\epsilon}{\beta_j+\epsilon},
\end{equation}
where $\beta_j$ are the eigenvalues of $B$.
For the $h$ eigenvalues below $n^{-16}$, each ratio is at most $2d$.
For the remaining eigenvalues, each ratio is at most
$1+2\delta+d\epsilon n^{16}$. Thus
\begin{equation}\label{eq:cube_root_eigenvalue_log_sum}
 \sum_{j=1}^d\log\frac{(1+2\delta)\beta_j+d\epsilon}{\beta_j+\epsilon}
 \le h\log(2d)+(d-h)(2\delta+d\epsilon n^{16})
 =h\log(2d)+o(1),
\end{equation}
where the first step follows from $\log(1+t)\le t$ for $t\ge0$, and the second step follows from $\delta\le hn^{-14}$, $h\le d\le n+1$, and $\epsilon=n^{-100}$.

The subspace $\operatorname{range}P\cap\operatorname{range}C$ has
dimension at least $(h-l)_+$. Let $\tau$ be the maximizing law on $E'$
defining $C$. Every unit vector $v$ in this intersection satisfies
\[
 v^*Cv\le\tr[PC]=\E_{i\sim\tau}[\|Pz_i\|^2]\le n^{-2},
\]
where the first step follows from $C\succeq0$ and $vv^*\preceq P$,
the second step follows from $C=\E_{i\sim\tau}[z_i z_i^*]$,
and the third step follows from $\|Pz_i\|^2\le n^{-2}$ on $E'$.
Consequently at least $(h-l)_+$ positive eigenvalues of $C$ are at most
$n^{-2}$. Define $D:=\Phi(E)-\Phi(E')$.
Eq.~\eqref{eq:cube_root_drop} gives $-\log\det_+(C)\le D$ and
 \begin{align}
 D&\ge(6\ell-1)l+(2\log n-1)(h-l)_+
 \ge(2\log n-1)(l+(h-l)_+)
 \ge(2\log n-1)h,\label{eq:cube_root_phi_drop_lower_bound}
 \end{align}
where the first step follows from the eigenvalue bound for $C$ and the
lower bound following Eq.~\eqref{eq:cube_root_drop},
the second step follows from $6\ell-1\ge2\log n-1$,
and the third step follows from $l+(h-l)_+\ge h$.
The uncorrected potential satisfies
\[
 \begin{aligned}
 V_{E'}(\lambda')-V_E(\lambda)
 &=\log\frac{\det(B'+\epsilon(C+P_0))}{\det(B+\epsilon I)}-\log\det_+(C)\\
 &\le h\log(2d)-\log\det_+(C)+o(1)\\
 &\le h\log(2d)+D+o(1),
 \end{aligned}
\]
where the first step follows from the coordinate-change identity above, the second step follows from Eq.~\eqref{eq:cube_root_determinant_ratio_bound} and Eq.~\eqref{eq:cube_root_eigenvalue_log_sum}, and the third step follows from $-\log\det_+(C)\le D$.
Consequently,
\begin{align}\label{eq:cube_root_corrected_potential_drop} 
 \mathcal V_{E'}(\lambda')-\mathcal V_E(\lambda)
 &=V_{E'}(\lambda')-V_E(\lambda)-2D \notag \\
 &\le h(\log(2d)-2\log n+1)+o(1) \notag \\
 &\le h(\log(2n+2)-2\log n+1)+o(1)\le-h\log(n)/2, 
\end{align}
where the first step follows from $\mathcal V_E=V_E+2\Phi(E)$ and the definition of $D$, the second step follows from Eq.~\eqref{eq:cube_root_phi_drop_lower_bound} and $V_{E'}(\lambda')-V_E(\lambda)\le h\log(2d)+D+o(1)$, the third step follows from $d\le n+1$, and the fourth step follows for sufficiently large $n$, using $h\ge1$ to absorb the $o(1)$ term.
The change in $\KL(\lambda\Vert\pi)$ is $o(1/V)$, whereas the
term $\mathcal V_E(\lambda)/V$ decreases by at least
$h\log(n)/(2V)$ by Eq.~\eqref{eq:cube_root_corrected_potential_drop}. Thus $(E',\lambda')$ has smaller objective value
than $(E,\lambda)$ for large $n$, contradicting the choice of the
minimizer. Therefore $B\succeq n^{-16}I$.

Set $M:=B+\epsilon I$.
Choose $F$ such that $e=F^*z$ and define $G:=M^{1/2}F$.
Since $F^*BF=I$ and $B\succeq n^{-16}I$, we have
$\|F\|_{\op}^2\le n^{16}$ and $G^*G\preceq2I$. For every $i\in E$,
\[
 \|e(i)\|^2=\|F^*z_i\|^2
 \le\|F^*\|_{\op}^2\|z_i\|^2=\|F\|_{\op}^2\|z_i\|^2
 \le n^{16}\|z_i\|^2\le n^{16}d\le n^{16}(n+1)\le n^{20},
\]
where the first step follows from $e(i)=F^*z_i$,
the second step follows from the definition of the operator norm,
the third step follows from $\|F^*\|_{\op}=\|F\|_{\op}$,
the fourth step follows from $\|F\|_{\op}^2\le n^{16}$,
the fifth step follows from $\|z_i\|^2\le d$,
the sixth step follows from $d\le n+1$,
and the seventh step follows from $n+1\le n^4$ for $n\ge2$.

\textbf{Proof of Part (c).}
For a probability law $\rho$ on $E$, set $C_\rho:=M^{-1/2}(\E_\rho[zz^*]+\epsilon I)M^{-1/2}$.
Compare the objective at $(E,\lambda)$ and $(E,\rho)$ and subtract
the first-variation identity at $\lambda$. The entropy remainder is
$\KL(\rho\Vert\lambda)$, and the log-determinant tangent deficit is
$\tr[C_\rho-I-\log C_\rho]$. Hence
\[
 \tr[C_\rho-I-\log C_\rho]\le V\KL(\rho\Vert\lambda).
\]
For a real function $f$ with $\E_\lambda f=0$, apply the bound on
$\tr[C_\rho-I-\log C_\rho]$ to $\rho_t(i):=(1+tf(i))\lambda_i$ for sufficiently small
$|t|$. Set $H:=M^{-1/2}\E_\lambda[fzz^*]M^{-1/2}$, so that $C_{\rho_t}=I+tH$. We obtain
\begin{equation}\label{eq:cube_root_h_hs_bound}
 \|M^{-1/2}\E_\lambda[fzz^*]M^{-1/2}\|_{\HS}^2\le V\E_\lambda[f^2],
\end{equation}
where the bound follows by dividing the tangent-deficit inequality by $t^2/2$ and letting $t\to0$.
The two sides converge to $\tr[H^2]=\|H\|_{\HS}^2$ and $V\E_\lambda[f^2]$, respectively.
It follows that
\[
 \|\E_\lambda[fee^*]\|_{\HS}\le2\sqrt{V\E_\lambda[f^2]},
\]
where we use $\E_\lambda[fee^*]=G^*HG$, which follows from $e=F^*z$ and $G=M^{1/2}F$.
The inequality $\|G^*HG\|_{\HS}\le\|G\|_{\op}^2\|H\|_{\HS}$, together with $\|G\|_{\op}^2\le2$ and Eq.~\eqref{eq:cube_root_h_hs_bound}, gives $\|\E_\lambda[fee^*]\|_{\HS}\le2\sqrt{V\E_\lambda[f^2]}$.
Taking the Hilbert--Schmidt inner product with $A$ and setting
$f:=e^*Ae-\E_\lambda[e^*Ae]$ yields the variance bound.

\textbf{Proof of Part (d).}
We have
\[
 \begin{aligned}
 \E_\rho[ee^*]-I
 &=F^*(\E_\rho[zz^*]-B)F\\
 &=G^*(C_\rho-I)G\\
 &\preceq \tfrac14 G^*G+C G^*(C_\rho-I-\log C_\rho)G\\
 &\preceq I/2+C G^*(C_\rho-I-\log C_\rho)G,
 \end{aligned}
\]
where the first step follows from $e=F^*z$ and $F^*BF=I$,
the second step follows from the definitions of $C_\rho$ and $G$,
the third step follows from applying $c-1\le1/4+C(c-1-\log c)$ to the eigenvalues of $C_\rho$,
and the fourth step follows from $G^*G\preceq2I$.
Taking the trace against the positive spectral projection of
$\E_\rho[ee^*]-2I$, and using $GG^*\preceq2I$, gives the asserted
positive-part bound.
\end{proof}

\subsection{Simultaneous tensor estimates for row or column differences}

We use quadratic variance control to obtain a nuclear-norm bound valid for all coefficient lists at a large set of anchors on one margin. The argument starts from an identity for row and column differences in singular coordinates.

\begin{definition}[Singular coordinates and coefficient lists]\label{def:cube_root_singular}
Let $S:X\times Y\to\{-1,1\}$ have real rank $r$, where $X,Y$ are finite
nonempty sets. Let $\mu_X,\mu_Y$ be positive probability laws on $X,Y$,
respectively. The weighted singular expansion of $S$ is
\[
 S(x,y)=u_x^*\Sigma v_y, ~~~ \text{where~~~}
 \E_{\mu_X}[u_xu_x^*]=\E_{\mu_Y}[v_yv_y^*]=I_r,~~~
 \Sigma:=\operatorname{diag}(\sigma_1,\ldots,\sigma_r)>0.
\]
Here the coordinates are given by a singular value decomposition of
$\operatorname{diag}(\sqrt{\mu_X})S\operatorname{diag}(\sqrt{\mu_Y})$, dividing
the left and right singular vectors by the respective square roots
of the weights. Thus $\tr[\Sigma^2]=1$ and
$\|\Sigma u_x\|=\|\Sigma v_y\|=1$ for all $x,y$.
For each $x\in X$ fix a finite index set $I_x$ and real coefficients
$c_{xit}$, $i\in I_x$, $t\in X$. For each $y\in Y$ fix a finite index
set $J_y$ and real coefficients $d_{yjz}$, $j\in J_y$, $z\in Y$. Define
\[
 a_{xt}:=\Sigma(u_x-u_t)/2,\qquad
 b_{yz}:=\Sigma(v_y-v_z)/2,
\]
\[
 B_{xi}:=\sum_t c_{xit}a_{xt},\quad
 A_{xi}:=\sum_t c_{xit}a_{xt}a_{xt}^*,\qquad
 C_{yj}:=\sum_z d_{yjz}b_{yz},\quad
 D_{yj}:=\sum_z d_{yjz}b_{yz}b_{yz}^*.
\]
Let $B_x,C_y$ be matrices with rows $B_{xi}^*,C_{yj}^*$.
Write $Y_x:=B_x^*B_x$, $Z_y:=C_y^*C_y$.

Define matrices indexed by $(i,j)\in I_x\times J_y$ at each anchor pair $(x,y)$ by
\[
 P_{xy}:=(B_xv_y)(C_yu_x)^*,\quad
 L_{xy}:=B_x\Sigma^{-1}C_y^*,\quad
 Q_{xy,ij}:=\tr[A_{xi}\Sigma^{-1}D_{yj}\Sigma^{-1}].
\]
\end{definition}

\begin{lemma}[The mixed identity]\label{lem:cube_root_mixed_identity}
For the sign matrix and coefficient lists in Definition~\ref{def:cube_root_singular},
we have
\[
 P_{xy,ij}+S(x,y)L_{xy,ij}+2Q_{xy,ij}
 =2v_y^*A_{xi}\Sigma^{-1} C_{yj}
  +2u_x^*D_{yj}\Sigma^{-1} B_{xi}.
\]
\end{lemma}

\begin{proof}
Fix $x,y,t,z$, and set $s:=S(x,y)$,
$h:=a_{xt}^*v_y$, $l:=b_{yz}^*u_x$ and
$w:=a_{xt}^*\Sigma^{-1}b_{yz}$. Then
$S(t,y)=s-2h$, $S(x,z)=s-2l$, and $S(t,z)=s-2h-2l+4w$.
Using $S(x,y)^2=S(t,y)^2=S(x,z)^2=S(t,z)^2=1$ gives
\[
 hl+sw+2w^2=2hw+2lw .
\]
Multiplying by $c_{xit}d_{yjz}$ and summing over $(t,z)\in X\times Y$
gives $P_{xy,ij}+sL_{xy,ij}+2Q_{xy,ij}$ on the left.
Summing the first term on the right over $z$ first, and the second
over $t$ first, gives the asserted identity.
\end{proof}

\begin{lemma}[Simultaneous tensor estimates for row or column differences]\label{lem:cube_root_uniform}
Let $S,\mu_X,\mu_Y,\Sigma$ and the coefficient lists be as in Definition~\ref{def:cube_root_singular}. Suppose $V\ge1$ and, for every symmetric matrix $F$,
\[
 \max\{\Var_{\mu_X}[u_x^*Fu_x],\Var_{\mu_Y}[v_y^*Fv_y]\}\le V\|F\|_{\HS}^2.
\]
Set $L:=10^5$. On at least one margin there is a single positive
semidefinite $r\times r$ matrix $Q$ of trace one such that on a set of anchors of
probability at least $3/4$ the following holds. In the row case, define
$J:=\Sigma^{-1}Q\Sigma^{-1}$. At each such $x$, for every finite list of coefficients,
\begin{equation}\label{eq:cube_root_all}
 \|B_x\|_*^2\le L(
 V\tr[Y_x]+\tr[\Sigma^{-1}Y_x]+r\sum_i\tr[A_{xi}J A_{xi}]
 ).
\end{equation}
Here $\|\cdot\|_*$ is the nuclear norm. The column version replaces
$(B_x,Y_x,A_{xi})$ by $(C_y,Z_y,D_{yj})$.
\end{lemma}
\begin{proof}
Suppose neither margin has the stated property. For each positive
semidefinite trace-one matrix $Q$, the row anchors admitting a list
that violates Eq.~\eqref{eq:cube_root_all} have $\mu_X$-mass greater than
$1/4$. Conditioning $\mu_X$ on this set gives a law dominated by $4\mu_X$.
At each selected anchor, choose a violating list and scale the coefficients
so that $\|B_x\|_*=1$. Define the polar decomposition
$B_x=R_x(B_x^*B_x)^{1/2}$ and $M_x:=B_x^*R_x=Y_x^{1/2}$. Then
\[
 \|R_x\|_{\op}\le1,\qquad \tr[M_x]=1,\qquad
 \tr[M_x^2]<1/(LV),\qquad \tr[\Sigma^{-1}M_x^2]<1/L.
\]
Let $K_Q$ be the mean of $\Sigma^{-1}(\sum_i A_{xi}^2)\Sigma^{-1}$
under the conditioned law. Then $\tr[Q K_Q]<1/(Lr)$.
Fix the law and coefficient lists for each $Q$. The sets
$\{Q':\tr[Q'K_Q]<1/(Lr)\}$ form an open cover of the compact set of
positive semidefinite trace-one matrices. Choose a finite subcover,
and let $\mathcal K$ be the convex hull of the corresponding matrices $K_Q$.
Suppose $\mathcal K$ is disjoint from
$\mathcal C:=\{F:F\preceq I/(Lr)\}$.
Choose a closest pair $K_0\in\mathcal K$, $F_0\in\mathcal C$, and set
$H:=K_0-F_0\ne0$. For every $K\in\mathcal K$ and $F\in\mathcal C$,
\[
 \tr[HK]\ge\tr[HK_0]>\tr[HF_0]\ge\tr[HF],
\]
where the first step follows from differentiating squared distance along segments in $\mathcal K$ at $K_0$, the second step follows from $\tr[H(K_0-F_0)]=\|H\|_{\HS}^2>0$, and the third step follows from differentiating along segments in $\mathcal C$ at $F_0$.
For every vector $a$ and every $t\ge0$, the matrix
$F=I/(Lr)-taa^*$ belongs to $\mathcal C$. The separating inequality
therefore forces $a^*Ha\ge0$, so $H\succeq0$.
Taking $F=I/(Lr)$ gives
$\tr[(H/\tr[H])K]>1/(Lr)$ for every $K\in\mathcal K$.
This contradicts the cover property at the trace-one matrix $H/\tr[H]$.
Thus $\mathcal K$ contains a matrix $\preceq I/(Lr)$.

Choose a convex combination of the conditioned row laws whose mean
matrix belongs to $\mathcal K\cap\mathcal C$, and denote this mixture
by $\widehat{\mu}_X$. An anchor in the mixture specifies both the
original row and the coefficient list chosen for that row. The marginal
on original rows is dominated by $4\mu_X$.
The same construction on the column margin gives $\widehat{\mu}_Y$
with column marginal dominated by $4\mu_Y$ and polar factors $T_y,N_y$
defined in the same manner as $R_x,M_x$. In particular
\begin{equation}\label{eq:cube_root_joint}
 \E_{\widehat{\mu}_X}[\sum_i A_{xi}^2],\ \E_{\widehat{\mu}_Y}[\sum_j D_{yj}^2]
 \preceq \Sigma^2/(Lr).
\end{equation}
Averages without subscripts below are over $\widehat{\mu}_X\otimes\widehat{\mu}_Y$.

Take the Hilbert--Schmidt inner product of the identity in
Lemma~\ref{lem:cube_root_mixed_identity} with $(R_xv_y)(T_yu_x)^*$.
The pairing with $P_{xy}$ has expectation
\[
 U:=\E[(v_y^*M_xv_y)(u_x^*N_yu_x)]\ge1-4/\sqrt L-4/L .
\]
The variance bound and marginal domination imply that both factors
in the definition of $U$ differ from one in $L^2$ by at most $2/\sqrt L$.
The expected pairing with $S(x,y)L_{xy}$ has absolute value at most
$4/L$, by Cauchy--Schwarz applied to $\Sigma^{-1/2}M_xv_y$ and
$\Sigma^{-1/2}N_yu_x$.
For $Q_{xy}$ the pairing is the inner product of
$\sum_i(R_xv_y)_iA_{xi}\Sigma^{-1}$ and
$\sum_j(T_yu_x)_j\Sigma^{-1}D_{yj}$.
Both matrices have expected squared Hilbert--Schmidt norm at most
$4/L$, since
$\E_{\widehat{\mu}_Y}[R_xv_yv_y^*R_x^*]\preceq4I$ for fixed $x$ and
$\E_{\widehat{\mu}_X}[\sum_i\|\Sigma^{-1}A_{xi}\|_{\HS}^2]\le1/L$
by Eq.~\eqref{eq:cube_root_joint}, with the analogous column estimates.

The pairing with the first term on the right of the mixed identity is
$2\langle F_x(v_yv_y^*),N_yu_x\rangle$, where
\[
 F_x(X):=\Sigma^{-1}\sum_i A_{xi}XR_x^* e_i,
 \qquad G:=\E_{\widehat{\mu}_Y}[v_yv_y^*]\preceq4I.
\]
Here $e_i$ is the standard coordinate vector indexed by $i\in I_x$.
For fixed $x$, the variance of $F_x(v_yv_y^*)$ under
$\widehat{\mu}_Y$ is at most the mean squared deviation from $F_x(I)$,
which is at most four times the variance under $\mu_Y$.
Symmetrizing the quadratic coefficient matrix for each output coordinate
allows application of the quadratic variance bound. Since $R_x$ is a
contraction, the sum of squared coefficient norms is at most
$\sum_i\|\Sigma^{-1}A_{xi}\|_{\HS}^2$.
Thus $\E[\|F_x(v_yv_y^*-G)\|^2]\le4V/L$.
Together with $\E[\|N_yu_x\|^2]\le4/(LV)$, Cauchy--Schwarz gives
\[
 |\E[\langle F_x(v_yv_y^*-G),N_yu_x\rangle]|\le4/L.
\]
For $g_x:=F_x(G)$ and every unit $a$,
\begin{equation}\label{eq:cube_root_gx_pointwise}
 |a^*g_x|^2\le\|GR_x^*\|_{\HS}^2\sum_i\|A_{xi}\Sigma^{-1}a\|^2.
\end{equation}
We obtain
\begin{equation}\label{eq:cube_root_gx_second_moment}
 \E_{\widehat{\mu}_X}[g_xg_x^*]\preceq16I/L,
\end{equation}
where the bound follows by averaging Eq.~\eqref{eq:cube_root_gx_pointwise} over $x$ for each unit vector $a$.
Since $0\preceq G\preceq4I$ and $R_x$ is a contraction of rank at most $r$, we have $\|GR_x^*\|_{\HS}^2\le16r$.
Applying Eq.~\eqref{eq:cube_root_joint} to $\Sigma^{-1}a$ gives $\E_{\widehat{\mu}_X}[\sum_i\|A_{xi}\Sigma^{-1}a\|^2]\le1/(Lr)$, so $\E_{\widehat{\mu}_X}[|a^*g_x|^2]\le16/L$.
We also obtain
\[
 \|\E_{\widehat{\mu}_X}[u_xg_x^*]\|_{\op}\le8/\sqrt L,
\]
where the bound follows from Cauchy--Schwarz applied to $a^*u_x$ and $b^*g_x$ for unit vectors $a,b$.
Their second moments are at most $4$ and $16/L$, respectively, by $\E_{\widehat{\mu}_X}[u_xu_x^*]\preceq4I$ and Eq.~\eqref{eq:cube_root_gx_second_moment}. Taking the supremum over $a,b$ gives $\sqrt{4\cdot16/L}=8/\sqrt L$ as the upper bound.
Since $\E_{\widehat{\mu}_Y}[N_y]$ is positive semidefinite of trace one,
the absolute expectation of $\langle g_x,N_yu_x\rangle$ is at most
$8/\sqrt L$. Applying the same estimates with row and column variables
exchanged, and including the coefficients in the mixed identity, yields
\[
 1-4/\sqrt L-4/L\le U\le 28/L+32/\sqrt L ,
\]
This contradicts the choice $L=10^5$, for which
$36/\sqrt L+32/L<1$.
\end{proof}

\subsection{Recursive prediction of transformed column vectors}

We first construct a single observation that controls the conditional variances of linear combinations of binary-valued linear tests. Iterating this construction gives small averaged posterior covariance with controlled mutual information.

\begin{lemma}[Simultaneous conditional-variance bounds]\label{lem:cube_root_one_observation}
Let $Y$ be a finite random variable with positive weights $\mu_Y(y)$ on
at most $2^r$ points, $r\ge2$. Let $w_y$ be real vectors in dimension
at most $r+1$, $\|w_y\|\le r^{10}$. Write $w:=w_Y$. For $L\ge1$
there is a finite observation $Z$, specified by a stochastic channel
$\Pr[Z=z\mid Y=y]$ depending only on $\mu_Y$, $(w_y)$, $r$ and $L$, with the following properties.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\setcounter{lemmapart}{0}
\lemmapart{part:cube_root_one_observation:information}
The mutual information between $Y$ and $Z$ satisfies
\[
 I(Y;Z)\lesssim (1+\E[\|w\|^2]/L)\log^2(2r).
\]
\lemmapart{part:cube_root_one_observation:variance} For every finite family of real vectors $g_j$ and scalars $c_j$ with
$g_j^*w_y\in\{0,1\}$ at every point, and every vector $m$ in the same space, define
\[
 b:=\sum_j c_jg_j,\qquad X:=\sum_j c_jg_j^{\otimes3}.
\]
The averaged conditional variance satisfies
\[
 \E[\Var(b^*w\mid Z)]\le
 4L^2\E[\|X(w-m,\cdot,\cdot)\|_{\HS}^2] .
\]
\end{itemize}
\end{lemma}
\begin{proof}
Consider the kernel
\[
 G_{xy}:=\exp(-\|w_x-w_y\|^2/(2L)),\qquad
 K_{xy}:=\sqrt{\mu_Y(x) \mu_Y(y)}G_{xy}.
\]
The vectors
\[
 \xi(w):=\exp(-\|w\|^2/(2L))
 \bigoplus_{j\ge0}\frac{w^{\otimes j}}{\sqrt{j!L^j}}
\]
have this Gram kernel $G$ by the exponential series. The tensor power of degree zero is the scalar one. Let $U$ have columns
$\sqrt{\mu_Y(y)}\xi(w_y)$, so $K=U^*U$. Write $R:=K^{1/2}$.
Define an auxiliary channel by $\Pr[Y=x,Z=y]=\pi_{xy}:=R_{xy}^2$.
Both marginals equal $\mu_Y$ since
\[
 \sum_yR_{xy}^2=(R^2)_{xx}=K_{xx}=\mu_Y(x),
\]
where the first step follows from the symmetry of $R$, the second step follows from $R^2=K$, and the third step follows from the definition of $K$ and $G_{xx}=1$.

For the general law, let $B$ index the interval containing
$\|w_Y\|^2/L$ in the partition $[0,1]$, $(2^{j-1},2^j]$, $j\ge1$.
Since $\|w_y\|\le r^{10}$ and $L\ge1$, the alphabet of $B$ has
size $O(\log(2r))$. For each value of $B$ with positive probability,
let $Z_B$ be the channel constructed above under the conditional law.
The required observation is the pair $(B,Z_B)$.

\textbf{Proof of Part (a).}
Suppose first that $\|w_y\|^2/L\le A$ for every $y$.
Let $U_{\le s}$ be the truncation of $U$ to degrees at most
$s:=\lceil10(A+\log(2r))\rceil$, and let $P$ be the orthogonal
projection onto $\operatorname{ran}U_{\le s}^*$.
Then $N:=\operatorname{rank}P\le(r+2)^{s+1}$.
For each unweighted feature vector $\xi(w_y)$, the squared norm of
its components of degree greater than $s$ is the upper tail above $s$
of a Poisson variable with mean $\|w_y\|^2/L\le A$.
Markov's inequality applied to the exponential of this Poisson variable
bounds that tail by $\exp((\exp(1)-1)A-s)$.
It follows that
\begin{align}\label{eq:cube_root_truncation_tail} 
 \|R(I-P)\|_{\HS}^2
 &=\|U(I-P)\|_{\HS}^2
 =\|(U-U_{\le s})(I-P)\|_{\HS}^2
 \le\|U-U_{\le s}\|_{\HS}^2 \notag \\
 &\le\exp((\exp(1)-1)A-s)
 \le\exp(-10\log(2r))=(2r)^{-10},
 \end{align} 
where the first step follows from $R^2=U^*U$, the second step follows from $U_{\le s}(I-P)=0$, the third step follows from $\|I-P\|_{\op}\le1$, the fourth step follows from averaging the Poisson tail bound over $\mu_Y$, the fifth step follows from $s\ge10(A+\log(2r))$, and the sixth step follows from the exponential identity.
For every $x,y$, we also have
\[
 |(RP)_{xy}|^2\le \mu_Y(x) P_{yy},
\]
where the bound follows from Cauchy--Schwarz applied to row $x$ of $R$ and column $y$ of $P$.
Their squared norms are $(R^2)_{xx}=\mu_Y(x)$ and $(P^2)_{yy}=P_{yy}$, respectively.
Define $\mathcal E:=\{(x,y):\pi_{xy}>4\mu_Y(x)P_{yy}\}$ and
$\delta:=\pi(\mathcal E)$. On $\mathcal E$, $|R_{xy}|>2|(RP)_{xy}|$;
therefore
\begin{align}
 \delta
 &=\sum_{(x,y)\in\mathcal E}R_{xy}^2
 \le4\sum_{(x,y)\in\mathcal E}|R_{xy}-(RP)_{xy}|^2 \notag \\
 &\le4\sum_{x,y}|R_{xy}-(RP)_{xy}|^2
 =4\|R(I-P)\|_{\HS}^2
 \le4(2r)^{-10},\label{eq:cube_root_exceptional_probability}
\end{align}
where the first step follows from the definition of $\delta$, the second step follows from $|R_{xy}|\le2|R_{xy}-(RP)_{xy}|$ on $\mathcal E$, the third step follows from nonnegativity of the summands, the fourth step follows from the Hilbert--Schmidt norm identity, and the fifth step follows from Eq.~\eqref{eq:cube_root_truncation_tail}.
Let $J:=\1_{\mathcal E}$, and let $I_j$ denote the mutual information of $Y,Z$ under the conditional law given $J=j$, with $I_1:=0$ when $\delta=0$. Then
\begin{align}\label{eq:cube_root_event_decomposition} 
 I(Y;Z) \le I(Y;Z,J)=I(Y;J)+I(Y;Z\mid J) =I(Y;J)+(1-\delta)I_0+\delta I_1,
\end{align}
where the first step follows from data processing in Lemma~\ref{lem:relative_entropy}\textup{(\ref{part:relative_entropy:data_processing})}, the second step follows from the chain rule in Lemma~\ref{lem:relative_entropy}\textup{(\ref{part:relative_entropy:information_chain})}, and the third step follows from the definition of conditional mutual information.

For the first term, we have
\begin{equation}\label{eq:cube_root_indicator_information}
 I(Y;J)\le\mathsf H(J)\le\log 2,
\end{equation}
where the first step follows from nonnegativity of $\mathsf H(J\mid Y)$ and the second step follows from $J\in\{0,1\}$.

For the second term, the conditional law $\pi(\cdot\mid\mathcal E^c)$ has density at most $4N/(1-\delta)$ relative to $\mu_Y\otimes(P_{yy}/N)_y$. Hence
\begin{equation}\label{eq:cube_root_regular_information}
 (1-\delta)I_0\le I_0\le\log\frac{4N}{1-\delta}\le\log(8N),
\end{equation}
where the first step follows from $I_0\ge0$, the second step follows by applying the product-law bound in Lemma~\ref{lem:relative_entropy}\textup{(\ref{part:relative_entropy:product})} with this density bound, and the third step follows from Eq.~\eqref{eq:cube_root_exceptional_probability} and $4(2r)^{-10}\le1/2$.

For the third term, we have
\begin{equation}\label{eq:cube_root_exceptional_information}
 \delta I_1\le\delta r\log 2\le4r(2r)^{-10}\log 2\le\log 2,
\end{equation}
where the first step follows from the alphabet bound in Lemma~\ref{lem:relative_entropy}\textup{(\ref{part:relative_entropy:entropy})} applied to the at most $2^r$ values of $Y$ under the conditional law given $J=1$ when $\delta>0$, the second step follows from Eq.~\eqref{eq:cube_root_exceptional_probability}, and the third step follows from $4r\le(2r)^{10}$ for $r\ge2$. When $\delta=0$, the first step holds by the convention $I_1=0$.

Combining the three bounds, we obtain
\begin{align}\label{eq:cube_root_bounded_information}
 I(Y;Z)&\le\log 2+\log(8N)+\log 2=\log(32N) \notag \\
 &\le\log 32+(s+1)\log(r+2)\lesssim(A+\log(2r))\log(2r),
\end{align}
where the first step follows by substituting Eq.~\eqref{eq:cube_root_indicator_information}, Eq.~\eqref{eq:cube_root_regular_information}, and Eq.~\eqref{eq:cube_root_exceptional_information} into Eq.~\eqref{eq:cube_root_event_decomposition}, the second step follows from the product rule for logarithms, the third step follows from $N\le(r+2)^{s+1}$, and the fourth step follows from $s=\lceil10(A+\log(2r))\rceil$.

Let $A_B$ be the upper endpoint of the bin containing $\|w_Y\|^2/L$. The dyadic bins give $A_B\le1+2\|w_Y\|^2/L$ pointwise. For an absolute constant $C>0$,
\begin{align}
 I(Y;Z_B\mid B) \le C(\E[A_B]+\log(2r))\log(2r) \le C(1+2\E[\|w\|^2]/L+\log(2r))\log(2r),\label{eq:cube_root_conditional_bin_information}
\end{align}
where the first step follows by applying Eq.~\eqref{eq:cube_root_bounded_information} with $A=A_b$ conditional on each bin $B=b$ of positive probability and averaging with weights $\Pr[B=b]$, and the second step follows from the pointwise bound on $A_B$.

Since $B$ is determined by $Y$, $I(Y;B)=\mathsf H(B)$. The entropy of the bin index satisfies
\begin{equation}\label{eq:cube_root_bin_entropy}
 \mathsf H(B)\le\log|\operatorname{supp}B|\lesssim\log(2r),
\end{equation}
where the first step follows from the entropy bound for a finite alphabet and the second step follows from $|\operatorname{supp}B|=O(\log(2r))$. Hence
\[
 I(Y;B,Z_B)=\mathsf H(B)+I(Y;Z_B\mid B)
 \lesssim(1+\E[\|w\|^2]/L)\log^2(2r),
\]
where the first step follows from the chain rule and the second step follows from Eq.~\eqref{eq:cube_root_conditional_bin_information} and Eq.~\eqref{eq:cube_root_bin_entropy}, using $\log(2r)\ge1$.
The resulting channel depends only on $\mu_Y$, $(w_y)$, $r$ and $L$.

\textbf{Proof of Part (b).}
For real $s,t,p$ define
\[
 P_p(s,t):=3st-s^2t-st^2+p(s-t)^2 .
\]
This is symmetric in $s,t$. For $t=0,1$ substitution gives
\begin{equation}\label{eq:cube_root_polynomial}
 P_p(s,t)=t+(p-t)(s-t)^2 .
\end{equation}
The identity holds for every real $p$. Define
$F:=\operatorname{diag}(b^*w_y)$.
The matrix with entries
\[
 K_{xy}\sum_j c_jP_{g_j^*m}(g_j^*w_x,g_j^*w_y)
\]
is symmetric. By Eq.~\eqref{eq:cube_root_polynomial} it is $KF+H$ where
\[
 H_{xy}:=K_{xy}\langle B_y,(w_x-w_y)^{\otimes2}\rangle,\qquad
 B_y:=X(m-w_y,\cdot,\cdot).
\]
We claim
\[
 \begin{aligned}
 H&=RE,\qquad
 \|E\|_{\HS}^2\le2L^2\sum_y\mu_Y(y)\|B_y\|_{\HS}^2.
 \end{aligned}
\]
For a fixed $y$ the vectors $\xi(w_x-w_y)$ have Gram matrix $G$.
Let $J_y$ be the isometry from $\operatorname{span}\{\xi(w_x)\}_x$
into the tensor space determined by $J_y\xi(w_x)=\xi(w_x-w_y)$.
If $\eta_y$ has degree-two component $\sqrt{2}LB_y$ and all other
components zero, then $v_y':=J_y^*\eta_y$ satisfies
$\|v_y'\|\le\sqrt{2}L\|B_y\|_{\HS}$ and
$\langle\xi(w_x),v_y'\rangle
=G_{xy}\langle B_y,(w_x-w_y)^{\otimes2}\rangle$.
Thus $H=U^*V$, where $V$ has columns $\sqrt{\mu_Y(y)}v_y'$.
The isometry $J:\operatorname{ran}R\to\operatorname{ran}U$
determined by $JRe_y=Ue_y$ satisfies $U=JR$.
Consequently $E:=J^*V$ gives $H=RE$ and the asserted norm bound.

The symmetry of $KF+H=KF+RE$ implies
$KF-FK=E^*R-RE$. In an orthonormal eigenbasis of $R$ with
eigenvalues $\lambda_i$, the identity $K=R^2$ gives, whenever
$\lambda_i+\lambda_j>0$,
\[
 (RF-FR)_{ij}
 =\frac{\lambda_j E_{ji}-\lambda_i E_{ij}}{\lambda_i+\lambda_j}.
\]
If $\lambda_i=\lambda_j=0$, then $(RF-FR)_{ij}=0$.
For every $i,j$, we therefore have
\begin{equation}\label{eq:cube_root_commutator_entrywise}
 |(RF-FR)_{ij}|^2\le |E_{ji}|^2+|E_{ij}|^2.
\end{equation}
It follows that
\[
 \begin{aligned}
 \E[\Var(b^*w_Y\mid Z)]
 &\le\E[(b^*w_Y-b^*w_Z)^2]
 =\sum_{x,y}R_{xy}^2(b^*w_x-b^*w_y)^2\\
 &=\|RF-FR\|_{\HS}^2
 \le\sum_{i,j}(|E_{ji}|^2+|E_{ij}|^2)
 =2\|E\|_{\HS}^2,
 \end{aligned}
\]
where the first step follows from the minimizing property of the conditional mean, the second step follows from $\Pr[Y=x,Z=y]=R_{xy}^2$, the third step follows from $F=\operatorname{diag}(b^*w_y)$, the fourth step follows from Eq.~\eqref{eq:cube_root_commutator_entrywise}, and the fifth step follows from the Hilbert--Schmidt norm identity.
This proves the variance bound in Part (b) for the auxiliary
channel. Applying this estimate within each bin and averaging with
the same vector $m$ proves Part (b) for $(B,Z_B)$.
\end{proof}

\begin{lemma}[Recursive prediction at one anchor]\label{lem:cube_root_local}
Let $r$ be sufficiently large and $\mu_Y$ a positive probability law on a
finite set $\mathcal Y$ of size at most $2^r$. Let $Y\sim \mu_Y$ and
$v:=v_Y\in\R^d$, where $d\le r+1$, $\E[vv^*]=I_d$ and
$\|v_y\|\le r^{10}$ for every $y\in\mathcal Y$. Fix a finite nonempty
list $(s_t)_{t\in\mathcal T}$ in $\R^d$ such that
$s_t^*v_y\in\{-1,1\}$ for every $t,y$. Fix an anchor $s$ in this list,
set $S:=s^*v$, $a_t:=(s-s_t)/2$, and, for $c\in\R^{\mathcal T}$,
define $M_j:=\sum_{t\in\mathcal T}c_ta_t^{\otimes j}$ for $j=1,2,3$.
Set
\[
 k:=10^4 r^{1/3},\quad
 D:=10^8r/k,\qquad L:=D/k .
\]
Then $L\ge1$ for sufficiently large $r$.
Fix $W\succeq I$ and a positive diagonal $\Sigma$ with operator norm at most one.
For integers $i\ge0$ define $F_0:=W^2$, $T_i:=F_i^{-1}$ and
\begin{align*}
 z^*F_{i+1}z:=\|Wz\|^2+\min_{c\in\R^{\mathcal T}}\{&
 k\|(F_i^{1/2})^{\otimes2}M_2\|^2+
 k^2\|(F_i^{1/2})^{\otimes3}M_3\|^2
 +r^{10}\|\Sigma^{-1}(z-M_1)\|^2\}.
\end{align*}
Suppose $\tr[T_1]\le D$. Write $w_i:=S T_i^{1/2}v$.
For $j_*:=1+\lceil\log r\rceil$ there is a finite
observation $Z$ of $Y$ with the following properties.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\setcounter{lemmapart}{0}
\lemmapart{part:cube_root_local:information} The observation $Z$ satisfies $I(Y;Z)=O(k\log^3(2r))$.
\lemmapart{part:cube_root_local:covariance} The averaged posterior covariance of $w_{j_*}$ is at most
$4r^{-10}I$.
\end{itemize}
\end{lemma}
\begin{proof}
For fixed $i$, define linear maps
\[
 \begin{aligned}
 \mathcal A_i c&:=(\sqrt{k}(F_i^{1/2})^{\otimes2}M_2,
 k(F_i^{1/2})^{\otimes3}M_3, r^{5}\Sigma^{-1}M_1),
 \\
 \mathcal Bz&:=(0,0,r^{5}\Sigma^{-1}z).
 \end{aligned}
\]
If $\mathcal P_i$ is the orthogonal projection onto
$\operatorname{ran}\mathcal A_i$, the minimum defining $F_{i+1}$ is
$\|(I-\mathcal P_i)\mathcal Bz\|^2$. Thus
\[
 F_{i+1}=W^2+\mathcal B^*(I-\mathcal P_i)\mathcal B\succ0.
\]
Also $F_1\succeq F_0$. Tensor powers preserve positive semidefinite
order, so increasing $F_i$ increases both tensor costs for every
fixed $c$, and hence increases the minimum. Induction gives
$F_{i+1}\succeq F_i$ for all $i$.
For a random vector $w$ and an observation $Z$, define
\[
 \E[\operatorname{Cov}(w\mid Z)]
 :=\E[(w-\E[w\mid Z])(w-\E[w\mid Z])^*].
\]
Refining $Z$ decreases this matrix in positive semidefinite order,
since each directional conditional mean minimizes mean squared error.
Let $Z_1$ be constant. At step $i\ge1$, set
$E_i:=\|\E[\operatorname{Cov}(w_i\mid Z_i)]\|_{\rm op}$.
Since $T_i\preceq I$ and $S^2=1$, we have $E_1\le1$ and $\|w_i\|\le r^{10}$. Moreover,
\[
 \begin{aligned}
 \E[\|w_i\|^2]
 =\E[S^2v^*T_i v]=\E[v^*T_i v]
 =\tr[T_i\E[vv^*]]
 =\tr[T_i]\le\tr[T_1]\le D,
 \end{aligned}
\]
where the first step follows from the definition of $w_i$, the second step follows from $S^2=1$, the third step follows from the quadratic-form trace identity, the fourth step follows from $\E[vv^*]=I_d$, the fifth step follows from $T_i\preceq T_1$, and the sixth step follows from the hypothesis on $T_1$.
For each value $z$ of $Z_i$ with positive probability, apply
Lemma~\ref{lem:cube_root_one_observation}\textup{(\ref{part:cube_root_one_observation:information}), (\ref{part:cube_root_one_observation:variance})} under $Y\mid Z_i=z$
with input $w_i$; denote the resulting output by $U_i$ and set
$Z_{i+1}:=(Z_i,U_i)$. Define $Z:=Z_{j_*}$.

\textbf{Proof of Part (a).}
For every $i\ge1$ and an absolute constant $C>0$,
\[
 \begin{aligned}
 I(Y;Z_{i+1})-I(Y;Z_i)
 &=I(Y;U_i\mid Z_i)\\
 &\le C\E[(1+\E[\|w_i\|^2\mid Z_i]/L)\log^2(2r)]
 =C(1+\E[\|w_i\|^2]/L)\log^2(2r)\\
 &\le C(1+D/L)\log^2(2r)
 =C(1+k)\log^2(2r)
 \le2Ck\log^2(2r),
 \end{aligned}
\]
where the first step follows from Lemma~\ref{lem:relative_entropy}\textup{(\ref{part:relative_entropy:information_chain})} applied to $Z_{i+1}=(Z_i,U_i)$, the second step follows from Lemma~\ref{lem:cube_root_one_observation}\textup{(\ref{part:cube_root_one_observation:information})} under each conditional law, the third step follows from the tower property of conditional expectation, the fourth step follows from $\E[\|w_i\|^2]\le D$, the fifth step follows from $L=D/k$, and the sixth step follows from $k\ge1$.

Summing the information increments over $O(\log(2r))$ steps gives
$I(Y;Z)=O(k\log^3(2r))$.

\textbf{Proof of Part (b).}
For a unit vector $h$, let $c$ attain the minimum defining
$F_{i+1}$ at $z:=T_{i+1}^{1/2}h$. Define
$g_t:=F_i^{1/2}a_t$, $b:=\sum_t c_tg_t$, and
$X:=\sum_t c_tg_t^{\otimes3}$. Since $z^*F_{i+1}z=1$, the nonnegative terms in the defining minimum give
\begin{equation}\label{eq:cube_root_local_tensor_residual}
 \|X\|_{\HS}^2\le1/k^2,\qquad
 \|\Sigma^{-1}(z-M_1)\|\le r^{-5}.
\end{equation}
The definitions give $h^*w_{i+1}-b^*w_i=S(z-M_1)^*v$. The vector $z-M_1$ is fixed once $h$ and the anchor are fixed. Hence
\[
 \begin{aligned}
 \E[(h^*w_{i+1}-b^*w_i)^2]
 &=\E[((z-M_1)^*v)^2]=\|z-M_1\|^2\\
 &\le\|\Sigma^{-1}(z-M_1)\|^2\le r^{-10},
 \end{aligned}
\]
where the first step follows from $S^2=1$, the second step follows from $\E[vv^*]=I_d$, the third step follows from $\|\Sigma\|_{\op}\le1$, and the fourth step follows from Eq.~\eqref{eq:cube_root_local_tensor_residual}.
The tensor $X$ depends on $h$ and the anchor, but not on $Z_i$.
Moreover, $g_t^*w_i=(1-Ss_t^*v)/2\in\{0,1\}$.
With $m:=\E[w_i\mid Z_i]$ and
$\mathcal C_i:=\E[\operatorname{Cov}(w_i\mid Z_i)]\preceq E_iI$,
\[
 \begin{aligned}
 \E[\|X(w_i-m,\cdot,\cdot)\|_{\HS}^2]
 &=\sum_{\alpha,\beta}X_{\cdot\alpha\beta}^*\mathcal C_iX_{\cdot\alpha\beta}\le E_i\sum_{\alpha,\beta}\|X_{\cdot\alpha\beta}\|^2
 =E_i\|X\|_{\HS}^2,
 \end{aligned}
\]
where the first step follows from expanding the contraction and the definition of $\mathcal C_i$, the second step follows from $\mathcal C_i\preceq E_iI$, and the third step follows from the Hilbert--Schmidt norm identity; here $X_{\cdot\alpha\beta}$ is the vector in the contracted index.
The construction of $U_i$ depends only on the conditional law of
$w_i$ given $Z_i$, so the same channel applies to every unit vector $h$.
For each value of $Z_i$, apply
Lemma~\ref{lem:cube_root_one_observation}\textup{(\ref{part:cube_root_one_observation:variance})}
to $b^*w_i$ and then average over $Z_i$.
Predict $h^*w_{i+1}$ by $\E[b^*w_i\mid Z_{i+1}]$. The squared error is at most twice the squared residual plus twice the squared prediction error for $b^*w_i$. Taking expectations and then the supremum over unit vectors $h$ gives
\[
 E_{i+1}\le qE_i+2r^{-10},\qquad q:=8(L/k)^2.
\]
Since $L/k=10^{-4}$, we have $q=8\cdot10^{-8}<\exp(-16)$. Iterating from $E_1\le1$ gives
\[
 E_{j_*}\le q^{j_*-1}+\frac{2r^{-10}}{1-q}
 \le r^{-16}+3r^{-10}\le4r^{-10},
\]
where the first step follows from the geometric sum, the second step follows from $j_*-1\ge\log r$ and $q<\exp(-16)$, and the third step follows from $r\ge1$.
\end{proof}

\subsection{Transporting local predictions between row anchors}

Gaussian interpolation allows predictions at different row anchors to be compared. The resulting transport argument produces a monochromatic rectangle whose mass is controlled by the information cost and the interpolation parameters.

\begin{definition}[Gaussian interpolation maps]\label{def:cube_root_interpolation}
Fix constants $C_0\ge1$ and $K_0\ge0$. Let $n$ be sufficiently large,
$1\le d\le n+1$, and let $(s_i)_{i\in X}$ be a finite nonempty list
of distinct unit vectors in $\R^d$. Let $W\succeq I_d$ satisfy
$\|Ws_i\|\le C\le C_0\log^{K_0}(2n)$ for every $i\in X$, and set
$z_i:=Ws_i/2$. In the Hilbert direct sum of the tensor powers of
$\R^d$, with degree zero equal to $\R$, define, for $a>0$,
\[
 \xi_a(z):=e^{-a\|z\|^2}
 \bigoplus_{l\ge0}\frac{(2a)^{l/2}z^{\otimes l}}{\sqrt{l!}},\qquad
 \mathcal H_a:=\overline{\operatorname{span}}\{\xi_a(z):z\in\R^d\}.
\]
Thus $\langle\xi_a(z),\xi_a(w)\rangle
=g_a(z,w):=\exp(-a\|z-w\|^2)$.
For $i\in X$ and $v\in\R^d$, let $J_{i,a}v\in\mathcal H_a$
be the minimum-norm solution of
\begin{equation}\label{eq:cube_root_interpolation}
 \langle\xi_a(z_h),J_{i,a}v\rangle
 =g_a(z_h,z_i)s_h^*v\qquad(h\in X).
\end{equation}
\end{definition}

\begin{lemma}[Comparison of two interpolation maps]\label{lem:cube_root_move_jet}
Let $J_{i,a}$ and $\mathcal H_a$ be as in
Definition~\ref{def:cube_root_interpolation}.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\setcounter{lemmapart}{0}
\lemmapart{part:cube_root_move_jet:linearity} For every $i\in X$ and $a>0$, the map
$J_{i,a}:\R^d\to\mathcal H_a$ is well defined and linear.
\lemmapart{part:cube_root_move_jet:norm} For every $i\in X$, $a>0$, and $v\in\R^d$, the interpolant $J_{i,a}v$ satisfies
\[
 (s_i^*v)^2\le\|J_{i,a}v\|^2
 \le (s_i^*v)^2+2\|W^{-1}v\|^2/a.
\]
\lemmapart{part:cube_root_move_jet:factorization} For $a>b'>0$, set $c:=ab'/(a-b')$.
There are linear isometries
$V_x:\mathcal H_{b'}\to\mathcal H_{b'}\otimes\mathcal H_{a-b'}$
for $x\in X$ and contractions
$A_i:\mathcal H_{b'}\otimes\mathcal H_{a-b'}\to\mathcal H_a$
for $i\in X$ such that, for every $i,x\in X$,
\[
 g_c(z_i,z_x)J_{i,a}=A_iV_xJ_{x,b'}.
\]
\lemmapart{part:cube_root_move_jet:monotonicity} For every $i\in X$ and $a>b'>0$, the interpolation maps satisfy
$J_{i,a}^*J_{i,a}\preceq J_{i,b'}^*J_{i,b'}$.
\end{itemize}
\end{lemma}

\begin{proof}
\textbf{Proof of Part (a).}
For every $a>0$, the Gaussian feature vectors $\xi_a(z_h)$, $h\in X$,
are linearly independent. A linear functional taking distinct values
at the points $z_h$ exists outside finitely many proper hyperplanes.
Polynomial interpolation in this coordinate, multiplied by the nonzero
Gaussian factors, gives arbitrary evaluations through finite-degree
feature vectors. The inverse Gram matrix therefore gives a unique
interpolant in $\operatorname{span}\{\xi_a(z_h):h\in X\}$.
Orthogonal projection onto this span preserves every interpolation
constraint, proving minimality and linearity.

\textbf{Proof of Part (b).}
The vector $\xi_a(z_i)$ defined in Definition~\ref{def:cube_root_interpolation}
has norm one: $\|\xi_a(z_i)\|^2=g_a(z_i,z_i)=1$, where the first step follows from the Gram kernel identity and the second step follows from the definition of $g_a$. Moreover,
\[
 |s_i^*v|=|\langle\xi_a(z_i),J_{i,a}v\rangle|
 \le\|\xi_a(z_i)\|\|J_{i,a}v\|
 =\|J_{i,a}v\|,
\]
where the first step follows from Eq.~\eqref{eq:cube_root_interpolation} with $h=i$, the second step follows from Cauchy--Schwarz, and the third step follows from $\|\xi_a(z_i)\|=1$.
A common translation of all points preserves
all inner products and acts unitarily, since its inverse is translation
by the opposite vector. In coordinates centered at $z_i$, the vector with components
$s_i^*v$ and $\sqrt{2/a} W^{-1}v$ in degrees zero and one,
and zero in all higher degrees, gives a feasible interpolant. The linear contribution after
removing the Gaussian factor is $2(z_h-z_i)^*W^{-1}v=(s_h-s_i)^*v$.
This proves the upper bound.

\textbf{Proof of Part (c).}
The assignment $\xi_a(z_h)\mapsto
\xi_{b'}(z_h)\otimes\xi_{a-b'}(z_h)$ extends to an isometry
on the span of the listed feature vectors; let $B$ be its adjoint.
Define $V_xu:=u\otimes\xi_{a-b'}(-b'z_x/(a-b'))$.
Define $A_i$ by applying translation by $az_i/(a-b')$ in the
second tensor factor and then applying $B$. Completing the square gives
\[
 b'\|z_h-z_x\|^2+(a-b')\|z_h-(az_i-b'z_x)/(a-b')\|^2
 =a\|z_h-z_i\|^2+c\|z_i-z_x\|^2 .
\]
For every $v\in\R^d$, the vectors
$g_c(z_i,z_x)J_{i,a}v$ and $A_iV_xJ_{x,b'}v$ belong to
$\operatorname{span}\{\xi_a(z_h):h\in X\}$. The definitions of $A_i,V_x$ and the completed-square identity
imply that these vectors have equal inner products with each
$\xi_a(z_h)$, so the vectors are equal.

\textbf{Proof of Part (d).}
For $a>b'>0$, Part (c) with $x=i$
gives $J_{i,a}=A_iV_iJ_{i,b'}$. Since $A_i$ is a contraction and $V_i$
is an isometry, $\|J_{i,a}v\|\le\|J_{i,b'}v\|$ for every $v\in\R^d$.
This is equivalent to $J_{i,a}^*J_{i,a}\preceq J_{i,b'}^*J_{i,b'}$.
\end{proof}

\begin{lemma}[A scale with overlapping row projections]\label{lem:cube_root_projection_overlap}
Let $n,d,X,(s_i),W,(z_i),(J_{i,a})$ be as in Definition~\ref{def:cube_root_interpolation}. Fix $t\in[1,n]$, a probability law $\mu_X$ on $X$, and $D\succeq I_d$. Set
\[
 B_0:=2,\qquad L:=\lceil\log_2(4d)\rceil,\qquad
 a_j:=t(2-j/L),\qquad \lambda_j:=8^{-j}/(16d)\quad(0\le j\le L).
\]
Write $U:=D^{-1/2}$, $B_{ij}:=J_{i,a_j}U$, and let $P_{ij}$ be the right singular projection of $B_{ij}$ for values at least $\lambda_j$. Set $r_j:=\sum_i\mu_X(i)\tr[P_{ij}]$ and $R:=\max_{0\le j\le L}B_0^{-j}r_j$. Define the potential
\[
 F(\mu_X,D):=\sum_{j=0}^L B_0^{-j}\sum_i\mu_X(i)\log\det(I+\lambda_j^{-2}B_{ij}^*B_{ij}).
\]
Then $\lambda_L^{-1}\le 2^{13}d^4$ and $(\log2)R\le F(\mu_X,D)\lesssim R\log^2(2n)+1$.
If $\mu_X\{i:P_{i0}\ne0\}>1/2$, every maximizing index $j$ satisfies $j<L$. For any such $j$, set $c:=a_ja_{j+1}/(a_j-a_{j+1})$,
$K_{ix}:=\sqrt{\mu_X(i)\mu_X(x)}g_c(z_i,z_x)$ and $\pi_{ix}:=|(K^{1/2})_{ix}|^2$. Then $\pi$ is a joint law with both marginals $\mu_X$, and
$\sum_{ix}\pi_{ix}\tr[P_{ij}P_{x,j+1}]\ge r_j/5$.
\end{lemma}
\begin{proof}
The choice of $L$ gives $4d\le2^L<8d$. Thus $d B_0^{-L}\le1/4$ and $\lambda_L^{-1}=16d(2^L)^3\le2^{13}d^4$. We first prove
\begin{equation}\label{eq:cube_root_compare_transport}
 (\log 2)R\le F(\mu_X,D)\le O(\log^2(2n))R+1.
\end{equation}
At a maximizing level, each selected singular value contributes at least $\log2$ before weighting. This proves the lower bound.
Each singular value of $B_{ij}$ above $\lambda_j$ contributes
$O(\log n)$ to the log determinant, since $\|B_{ij}\|_{\op}\le2$ and $\lambda_j^{-1}\le2^{13}d^4$.
Each value in $[\lambda_l,\lambda_{l-1})$, with $l>j$, contributes
at most $8^{-2(l-1-j)}$, and the number of such values is at most
$\rank P_{il}$ by Lemma~\ref{lem:cube_root_move_jet}\textup{(\ref{part:cube_root_move_jet:monotonicity})}.
Values below $\lambda_L$ contribute at most $d8^{-2(L-j)}$ in total.
After weighting by $B_0^{-j}$, the contribution at level $j$ from values between $\lambda_L$ and $\lambda_j$ is at most $B_0R/(1-B_0/64)$, since $r_l\le B_0^lR$. The total contribution below $\lambda_L$ is at most $dB_0^{-L}/(1-B_0/64)<1$. Summing over $L+1=O(\log(2n))$ levels proves Eq.~\eqref{eq:cube_root_compare_transport}.

Now suppose $\mu_X\{i:P_{i0}\ne0\}>1/2$. Then $R\ge r_0>1/2$, whereas $B_0^{-L}r_L\le dB_0^{-L}\le1/4$. Hence every maximizing index satisfies $j<L$. For such a $j$, maximality gives $r_{j+1}\le B_0r_j$, and we have
\begin{equation}\label{eq:cube_root_tail_transport}
 \sum_x \mu_X(x)\|B_{x,j+1}(I-P_{x,j+1})\|_{\HS}^2
 \le 6\lambda_{j+1}^2 r_j .
\end{equation}
For this last inequality the terms at levels $l\ge j+2$ after division
by $\lambda_{j+1}^2 r_j$ sum to at most
$\sum_{h\ge0}8^{-2h}B_0^{h+2}=B_0^2/(1-B_0/64)=128/31<5$. The remaining values below $\lambda_L$ contribute at most $dB_0^{-L}B_0/R<1$ after the same division.

Fix an index $j$ attaining $R=B_0^{-j}r_j$, and define
$P_i:=P_{ij}$ and $Q_i:=P_{i,j+1}$. Let $P$ and $Q$ be the block diagonal
projections with blocks $P_i$ and $Q_i$, respectively.
With $K$ as in the statement, let $T:=K\otimes I_d$. Then
\begin{equation}\label{eq:cube_root_cross_transport}
 \|PT(I-Q)\|_*\le (\sqrt{6}/8)r_j .
\end{equation}
Define $H_i$ on the left singular vectors of $B_{ij}$ as follows.
For a singular value at least $\lambda_j$, $H_i$ maps the left singular
vector to the corresponding right singular vector divided by that
singular value. On the orthogonal complement of these left singular
vectors, $H_i$ is zero. Thus $H_iB_{ij}=P_i$.
Lemma~\ref{lem:cube_root_move_jet}\textup{(\ref{part:cube_root_move_jet:factorization})}
factors $PT(I-Q)$ through the block operators
$\sqrt{\mu_X(i)}H_iA_i$ and
$\sqrt{\mu_X(x)}V_xB_{x,j+1}(I-Q_x)$. The sums of squared
Hilbert--Schmidt norms are at most $r_j/\lambda_j^2$ and
$6\lambda_{j+1}^2r_j$ respectively. For compatible finite-rank
operators $A,B$, let $AB=\mathcal U|AB|$ be a polar decomposition,
where $|AB|:=((AB)^*AB)^{1/2}$ and $\|\mathcal U\|_{\op}\le1$. First,
\begin{equation}\label{eq:cube_root_polar_hs_bound}
 \|A^*\mathcal U\|_{\HS}^2
 =\tr[\mathcal U^*AA^*\mathcal U]
 =\tr[AA^*\mathcal U\mathcal U^*]\le\tr[AA^*]=\|A\|_{\HS}^2,
\end{equation}
where the first step follows from the definition of the Hilbert--Schmidt norm, the second step follows from cyclicity of trace, the third step follows from $\mathcal U\mathcal U^*\preceq I$, and the fourth step follows from the Hilbert--Schmidt norm identity. Therefore
\[
 \begin{aligned}
 \|AB\|_*&=\tr[|AB|]=\tr[\mathcal U^*AB]\le\|A^*\mathcal U\|_{\HS}\|B\|_{\HS}
 \le\|A\|_{\HS}\|B\|_{\HS},
 \end{aligned}
\]
where the first step follows from the definition of the nuclear norm, the second step follows from the polar decomposition, the third step follows from Cauchy--Schwarz, and the fourth step follows from Eq.~\eqref{eq:cube_root_polar_hs_bound}. These calculations take place in the finite-dimensional spans of the ranges and adjoint ranges. Applying this inequality to the two factors gives
Eq.~\eqref{eq:cube_root_cross_transport}.

Lemma~\ref{lem:cube_root_move_jet}\textup{(\ref{part:cube_root_move_jet:monotonicity})} gives $B_{ij}^*B_{ij}\preceq B_{i,j+1}^*B_{i,j+1}$. For $v\in\R^d$, set $w:=(I-Q_i)v$. Then
\begin{equation}\label{eq:cube_root_projection_quadratic_form}
 \lambda_j^2\|P_iw\|^2
 \le w^*B_{ij}^*B_{ij}w
 \le w^*B_{i,j+1}^*B_{i,j+1}w \le\lambda_{j+1}^2\|w\|^2
 \le\lambda_{j+1}^2\|v\|^2,
\end{equation}
where the first step follows from the spectral threshold defining $P_i$, the second step follows from the matrix order above, the third step follows from the spectral threshold defining $Q_i$, and the fourth step follows from contractivity of $I-Q_i$. Taking the supremum over unit vectors gives
\[
 \|P_i(I-Q_i)\|_{\op}\le\lambda_{j+1}/\lambda_j=1/8,
\]
where the first step follows from Eq.~\eqref{eq:cube_root_projection_quadratic_form} and the second step follows from the definition of $\lambda_j$. For the projection difference, we have
\begin{align}
 \tr[(P_i-Q_i)^2]
 &=\tr[Q_i]-\tr[P_i]+2\tr[P_i(I-Q_i)] \notag \\*
 &=\tr[Q_i]-\tr[P_i]+2\|(I-Q_i)P_i\|_{\HS}^2,\label{eq:cube_root_projection_trace_identity}
\end{align}
where the first step follows from $P_i^2=P_i$, $Q_i^2=Q_i$, and cyclicity of trace, and the second step follows from the Hilbert--Schmidt trace identity and $(I-Q_i)^2=I-Q_i$.
The error term satisfies
\begin{equation}\label{eq:cube_root_projection_error_bound}
 \|(I-Q_i)P_i\|_{\HS}^2
 \le\rank(P_i)\|P_i(I-Q_i)\|_{\op}^2
 \le\rank(P_i)/64,
\end{equation}
where the first step follows from $\rank((I-Q_i)P_i)\le\rank(P_i)$, the Hilbert--Schmidt/operator-norm bound, and invariance of the operator norm under adjoints, and the second step follows from $\|P_i(I-Q_i)\|_{\op}\le1/8$.
Averaging gives
\begin{align}\label{eq:cube_root_projection_difference} 
 \tr[T(P-Q)^2]
 =\sum_i\mu_X(i)\tr[(P_i-Q_i)^2]
 \le r_{j+1}-r_j+2r_j/64
 \le(1+2/64)r_j=(33/32)r_j,
\end{align}
where the first step follows from the block diagonal form of $P,Q$ and $T_{ii}=\mu_X(i)I_d$, the second step follows from Eq.~\eqref{eq:cube_root_projection_trace_identity}, Eq.~\eqref{eq:cube_root_projection_error_bound}, and the definitions of $r_j,r_{j+1}$, the third step follows from $r_{j+1}\le2r_j$, and the fourth step follows from $1+2/64=33/32$.
For the first factor, we have
\begin{equation}\label{eq:cube_root_projection_first_factor}
 \|PT^{1/2}\|_{\HS}^2=\tr[TP]=r_j,
\end{equation}
where the first step follows from the Hilbert--Schmidt trace identity, $P^2=P$, and cyclicity of trace, and the second step follows from $T_{ii}=\mu_X(i)I_d$ and the definition of $r_j$.
For the second factor, we have
\begin{equation}\label{eq:cube_root_projection_second_factor}
 \|T^{1/2}(Q-P)\|_{\HS}^2
 =\tr[T(P-Q)^2]\le(33/32)r_j,
\end{equation}
where the first step follows from the Hilbert--Schmidt trace identity, self-adjointness of $Q-P$, and cyclicity of trace, and the second step follows from Eq.~\eqref{eq:cube_root_projection_difference}.
It follows that
\begin{equation}\label{eq:cube_root_projection_correction}
 \|PT(Q-P)\|_*
 \le\|PT^{1/2}\|_{\HS}\|T^{1/2}(Q-P)\|_{\HS}
 \le\sqrt{33/32}\,r_j,
\end{equation}
where the first step follows from the Hilbert--Schmidt product bound applied to $PT^{1/2}$ and $T^{1/2}(Q-P)$, and the second step follows from Eq.~\eqref{eq:cube_root_projection_first_factor} and Eq.~\eqref{eq:cube_root_projection_second_factor}.
Finally,
\begin{equation}\label{eq:cube_root_offdiagonal_nuclear} 
 \|PT(I-P)\|_*
 \le\|PT(I-Q)\|_*+\|PT(Q-P)\|_* \le(\sqrt{6}/8+\sqrt{33/32})r_j<(4/3)r_j, 
\end{equation}
where the first step follows from the triangle inequality, the second step follows from Eq.~\eqref{eq:cube_root_cross_transport} and Eq.~\eqref{eq:cube_root_projection_correction}, and the third step follows from $\sqrt{6}/8+\sqrt{33/32}<4/3$.
For positive $X,Y$, pairing $X^2-Y^2$ with the sign of $X-Y$
in an eigenbasis of $X-Y$ gives
\begin{equation}\label{eq:cube_root_trace_pairing}
 \tr[|X-Y|(X+Y)]\ge\tr[(X-Y)^2].
\end{equation}
Each diagonal entry of $X+Y$ in this eigenbasis dominates the
absolute value of the corresponding eigenvalue of $X-Y$.
Diagonalizing $X^2-Y^2$ bounds its absolute trace pairing with
$\operatorname{sign}(X-Y)$ by $\|X^2-Y^2\|_*$.
Set $S_0:=T^{1/2}$ and $R_0:=I-2P$. Applying Eq.~\eqref{eq:cube_root_trace_pairing} with $X=S_0$ and $Y=R_0S_0R_0$ gives
\[
 \begin{aligned}
 8\|PS_0(I-P)\|_{\HS}^2
 &=\|S_0-R_0S_0R_0\|_{\HS}^2\le\|T-R_0TR_0\|_*
 =4\|PT(I-P)\|_*,
 \end{aligned}
\]
where the first step follows from the off-diagonal blocks of $S_0-R_0S_0R_0$, the second step follows from the nuclear-norm bound on the trace pairing and $R_0^2=I$, and the third step follows from the singular values of the off-diagonal blocks of $T-R_0TR_0$. Dividing by eight gives
\begin{equation}\label{eq:cube_root_offdiagonal_hs}
 \|PS_0(I-P)\|_{\HS}^2\le\|PT(I-P)\|_*/2.
\end{equation}
Hence
\begin{equation}\label{eq:cube_root_compressed_hs_lower_bound}
 \|PS_0P\|_{\HS}^2
 =r_j-\|PS_0(I-P)\|_{\HS}^2
 \ge r_j-\|PT(I-P)\|_*/2
 \ge r_j/3,
\end{equation}
where the first step follows from $\|PS_0\|_{\HS}^2=\tr[TP]=r_j$ and the orthogonal decomposition $I=P+(I-P)$, the second step follows from Eq.~\eqref{eq:cube_root_offdiagonal_hs}, and the third step follows from Eq.~\eqref{eq:cube_root_offdiagonal_nuclear}.
To compare the projections at the two levels, insert $I=Q+(I-Q)$ between $S_0$ and $P$. We obtain
\begin{align}
 \|PS_0P\|_{\HS}
 &\le\|PS_0QP\|_{\HS}+\|PS_0(I-Q)P\|_{\HS} \notag \\*
 &\le\|PS_0Q\|_{\HS}+\|PS_0\|_{\HS}\|(I-Q)P\|_{\op}
 \le\|PS_0Q\|_{\HS}+\sqrt{r_j}/8,\label{eq:cube_root_overlap_comparison}
\end{align}
where the first step follows from the triangle inequality, the second step follows from $\|AB\|_{\HS}\le\|A\|_{\HS}\|B\|_{\op}$ and $\|P\|_{\op}\le1$, and the third step follows from $\|PS_0\|_{\HS}^2=r_j$ and the blockwise bound $\|(I-Q_i)P_i\|_{\op}\le1/8$.
Both marginals of $\pi$ equal $\mu_X$ because $K$ is positive semidefinite and $K_{ii}=\mu_X(i)$. It follows that
\begin{equation}\label{eq:cube_root_overlap_transport}
 \sum_{ix}\pi_{ix}\tr[P_iQ_x]=\|PS_0Q\|_{\HS}^2
 \ge (1/\sqrt{3}-1/8)^2r_j\ge r_j/5,
\end{equation}
where the first step follows from the blocks of $S_0=K^{1/2}\otimes I_d$, the second step follows by combining Eq.~\eqref{eq:cube_root_compressed_hs_lower_bound} and Eq.~\eqref{eq:cube_root_overlap_comparison}, and the third step follows from $(1/\sqrt{3}-1/8)^2\ge1/5$.
\end{proof}

\begin{lemma}[From local predictions to a rectangle]\label{lem:cube_root_transport}
Let $X,s_i,W,C,g_a$ and $J_{i,a}$ be as in Definition~\ref{def:cube_root_interpolation}.
Let $\mu_Y$ be a positive probability law on a nonempty finite set $\mathcal Y$,
and let $v_y\in\R^d$ satisfy
$S_{iy}:=s_i^*v_y\in\{-1,1\}$ for all $(i,y)\in X\times\mathcal Y$
and $\E_{Y\sim \mu_Y}[v_Yv_Y^*]=I_d$.
Fix $t\in[1,n]$ and $b\ge0$. Suppose that for every $x\in X$ there
is a finite observation $Z_x$ of $Y\sim \mu_Y$ such that
\[
 I(Y;Z_x)\le b,\qquad
 C_x:=\E[\operatorname{Cov}(v_Y\mid Z_x)],\qquad
 \|J_{x,t}C_x^{1/2}\|_{\HS}\le4\sqrt d\,n^{-5}.
\]
For every probability law $\mu_X$ on $X$, the product law
$\mu:=\mu_X\otimes\mu_Y$ admits a rectangle $R\subseteq X\times\mathcal Y$
on which $S$ is constant and
\[
 -\log\mu(R)
 =O(1+(1+C^2)t\log^5(2n)+b\log^3(2n)).
\]
\end{lemma}
\begin{proof}
Start with the given row law and $D=I$. At each state $(\mu_X,D)$, use the scales, matrices and potential $F$ of Lemma~\ref{lem:cube_root_projection_overlap}. These maps are defined on the original row list throughout. Stop as soon as the set $G:=\{i:P_{i0}=0\}$ has $\mu_X$-mass at least $1/2$.
At each earlier state, choose a maximizing index $j<L$ as in the lemma and use its parameter $c$, kernel $K$, and joint law $\pi$. Write $P_i:=P_{ij}$ and $Q_i:=P_{i,j+1}$.
Sample an anchor $x\sim\mu_X$. For each sampled value $x$ with
$\mu_X(x)>0$, define the proposed next state $(\mu_X',D')$ by
\[
 \mu_X'(i):=\frac{\pi_{ix}}{\mu_X(x)},\qquad
 D':=D+\lambda_L^{-2}J_{x,t}^*J_{x,t}.
\]
Define $A_x:=UJ_{x,t}^*J_{x,t}U$ and $\Theta_x:=I-(I+\lambda_L^{-2}A_x)^{-1}$. In the coordinates determined by $U=D^{-1/2}$,
\[
 D'^{-1}=U(I+\lambda_L^{-2}A_x)^{-1}U=U(I-\Theta_x)U,
\]
where the first step follows from factoring $D'=U^{-1}(I+\lambda_L^{-2}A_x)U^{-1}$ and the second step follows from the definition of $\Theta_x$. Moreover,
\[
 \lambda_L^{-2}A_x
 \succeq \lambda_L^{-2}B_{x,j+1}^*B_{x,j+1}
 \succeq \lambda_L^{-2}\lambda_{j+1}^2Q_x
 \succeq Q_x,
\]
where the first step follows from Lemma~\ref{lem:cube_root_move_jet}\textup{(\ref{part:cube_root_move_jet:monotonicity})} with $t\le a_{j+1}$, the second step follows from the spectral threshold defining $Q_x$, and the third step follows from $\lambda_{j+1}\ge\lambda_L$. Consequently,
\[
 \Theta_x\succeq I-(I+Q_x)^{-1}=Q_x/2,
\]
where the first step follows from inverse order and the second step follows from $Q_x^2=Q_x$. At row $i$ and level $j$,
replacing $D$ by $D'$ decreases the log determinant by at least
\[
 \tr[\Theta_x B_{ij}^*(\lambda_j^2 I+B_{ij}B_{ij}^*)^{-1}B_{ij}]
 \ge \tr[Q_xP_i]/4.
\]
The determinant identity on the output space and the tangent upper
bound for log determinant give this estimate. The other levels are
nonincreasing at each fixed row. Averaging over $x\sim\mu_X$
and applying Eq.~\eqref{eq:cube_root_overlap_transport} therefore gives
\[
 \E_x[F(\mu_X',D')]\le F(\mu_X,D)-R/20.
\]

We next truncate the proposed conditional laws to bound the
likelihood ratios relative to the current row law.
Truncating the feature expansion of $K$ at degree
$\lceil100(1+cC^2+\log n)\rceil$ gives a Gram matrix of rank at most
$N:=(d+1)^{\lceil100(1+cC^2+\log n)\rceil+1}$.
The omitted trace is at most $n^{-90}$ by the exponential Markov
inequality with parameter one for a Poisson variable of mean at most
$cC^2/2$; here $c\le4tL$.
Let $E$ project orthogonally onto the range of this truncated Gram matrix.
Then
\[
 \|K^{1/2}E-K^{1/2}\|_{\HS}^2\le n^{-90},
 \qquad |(K^{1/2}E)_{ix}|^2\le\mu_X(i)E_{xx}.
\]
We delete pairs satisfying $\pi_{ix}>4\mu_X(i)E_{xx}$, whose total
probability is at most $4n^{-90}$. We also delete anchors satisfying
$E_{xx}>Nn^{40}\mu_X(x)$, of total probability at most $n^{-40}$,
and anchors losing more than half the conditional probability given the anchor
in the pair deletion, of total probability at most $8n^{-90}$.
Conditioning $\pi$ on the remaining pairs and anchors changes the
expected new potential by $O(n^{-40}n\log^2 n)$. Each row contribution
is $O(n\log^2 n)$ by $\|B_{ij}\|_{\op}\le2$, $\lambda_j^{-1}\le2^{13}d^4$ and $L=O(\log n)$. The potential is affine in the row law, and $R\ge r_0\ge\mu_X(G^c)>1/2$ before stopping.
Some remaining anchor and its conditional row law therefore decrease
the potential by at least $R/40$ and have likelihood ratio at most
$8Nn^{40}$ relative to the current law. We choose this anchor and
conditional law for the next state.

While $\mu_X(G)<1/2$, Eq.~\eqref{eq:cube_root_compare_transport} and $R>1/2$ give $F\lesssim R\log^2(2n)$. Each update therefore multiplies $F$ by at most $1-c_1/\log^2(2n)$ for an absolute $c_1>0$. The initial potential is $O(n\log^2(2n))$, and every state before stopping has $F\ge(\log 2)R>(\log 2)/2$. Consequently the iteration stops after $O(\log^3(2n))$ updates. Since $c\le4tL$, each update
adds at most $\log(8Nn^{40})=O((1+C^2)t\log^2(2n))$ to the row
log likelihood. The accumulated row log-likelihood bound is $O((1+C^2)t\log^5(2n))$.
At termination, $G$ has at least half the current row mass.
For each $i\in G$, we have
\begin{equation}\label{eq:cube_root_terminal_operator_norm}
 \|J_{i,a_0}U\|_{\op}\le\lambda_0=1/(16d),
\end{equation}
where the first step follows from $P_{i0}=0$ and the second step follows from the definition of $\lambda_0$. Hence
\begin{equation}\label{eq:cube_root_terminal_row_norm}
 \|Us_i\|
 =\sup_{\|v\|=1}|v^*Us_i|
 =\sup_{\|v\|=1}|s_i^*Uv| \le\sup_{\|v\|=1}\|J_{i,a_0}Uv\|
 =\|J_{i,a_0}U\|_{\op}
 \le 1/(16d),
\end{equation}
where the first step follows from norm duality, the second step follows from $U=U^*$, the third step follows from Lemma~\ref{lem:cube_root_move_jet}\textup{(\ref{part:cube_root_move_jet:norm})}, the fourth step follows from the definition of the operator norm, and the fifth step follows from Eq.~\eqref{eq:cube_root_terminal_operator_norm}.

For each selected anchor, take its specified observation, with these
observations conditionally independent given $Y$.
Write $Z_j$ for the resulting outputs and $Z$ for the joint output of these observations.
For the conditional entropy, we have
\begin{equation}\label{eq:cube_root_conditional_entropy_sum}
 \mathsf H(Z\mid Y)=-\E[\log p_{Z\mid Y}(Z\mid Y)]=-\sum_j\E[\log p_{Z_j\mid Y}(Z_j\mid Y)]=\sum_j\mathsf H(Z_j\mid Y),
\end{equation}

where the first step follows from the definition of conditional entropy, the second step follows from conditional independence of the $Z_j$ given $Y$ and linearity of expectation, and the third step follows from the definition of conditional entropy.
For the entropy deficit, we have

\begin{equation}\label{eq:cube_root_entropy_deficit}
 \KL(p_Z\Vert\otimes_j p_{Z_j})=\E[\log\frac{p_Z(Z)}{\prod_jp_{Z_j}(Z_j)}]=\sum_j\mathsf H(Z_j)-\mathsf H(Z)\ge0,
\end{equation}

where the first step follows from the definition of relative entropy, the second step follows by expanding the logarithm and applying the definition of entropy, and the third step follows from nonnegativity of relative entropy in Lemma~\ref{lem:relative_entropy}\textup{(\ref{part:relative_entropy:data_processing})}.

Combining the conditional entropy formula in Eq.~\eqref{eq:cube_root_conditional_entropy_sum} with the entropy deficit formula in Eq.~\eqref{eq:cube_root_entropy_deficit} gives
 \begin{align}\label{eq:cube_root_joint_information}
 \sum_j I(Y;Z_j)
 &=\sum_j[\mathsf H(Z_j)-\mathsf H(Z_j\mid Y)]  =\sum_j\mathsf H(Z_j)-\mathsf H(Z\mid Y) \notag\\*
 &=I(Y;Z)+\KL(p_Z\Vert\otimes_jp_{Z_j})\ge I(Y;Z), 
 \end{align}

where the first step follows from symmetry of mutual information and the entropy formula in Lemma~\ref{lem:relative_entropy}\textup{(\ref{part:relative_entropy:entropy})}, the second step follows from Eq.~\eqref{eq:cube_root_conditional_entropy_sum}, the third step follows from the same entropy formula and Eq.~\eqref{eq:cube_root_entropy_deficit}, and the fourth step follows from nonnegativity of the relative entropy in Eq.~\eqref{eq:cube_root_entropy_deficit}.
Define $C_*:=\E[\operatorname{Cov}(v_Y\mid Z)]$.
Since $Z$ refines each selected observation and $\E_{\mu_Y}[vv^*]=I$,
we have $C_*\preceq I$ and $C_*\preceq C_x$ for each selected anchor.
Index the selected anchors by $x_1,\ldots,x_m$, including repetitions, where $m=O(\log^3 n)$, and write $J_j:=J_{x_j,t}$. Then
\begin{equation}
 \sum_{j=1}^m\tr[J_j^*J_jC_*] \le \sum_{j=1}^m\tr[J_j^*J_jC_{x_j}] = \sum_{j=1}^m\|J_jC_{x_j}^{1/2}\|_{\HS}^2 \le 16mdn^{-10},\label{eq:cube_root_transport_trace_sum}
\end{equation}
where the first step follows from $\tr[J_j(C_{x_j}-C_*)J_j^*]\ge0$ since $C_*\preceq C_{x_j}$, the second step follows from the Hilbert--Schmidt trace identity, and the third step follows from the bound $\|J_jC_{x_j}^{1/2}\|_{\HS}\le4\sqrt{d}n^{-5}$ for each $j$.
Consequently,
\begin{align}
 \tr[DC_*]
 &=\tr[C_*]+\lambda_L^{-2}\sum_{j=1}^m\tr[J_j^*J_jC_*]
 \le d+\lambda_L^{-2}\sum_{j=1}^m\tr[J_j^*J_jC_*] \notag \\*
 &\le d+16m\lambda_L^{-2}d n^{-10}
 \le d+2^{30}m d^9 n^{-10}
 \le d+O(\log^3(2n)/n)\le d+1,\label{eq:cube_root_posterior_trace_bound}
\end{align}
where the first step follows from the updates defining $D$, the second step follows from $C_*\preceq I_d$, the third step follows from Eq.~\eqref{eq:cube_root_transport_trace_sum}, the fourth step follows from $\lambda_L^{-1}\le2^{13}d^4$, the fifth step follows from $m=O(\log^3(2n))$ and $d\le n+1$, and the sixth step follows from sufficiently large $n$.
For $i\in G$, we have $s_i^*C_*s_i\le\|Us_i\|^2\tr[DC_*]\le(d+1)/(16d)^2$, where the first step bounds the largest eigenvalue of $D^{1/2}C_*D^{1/2}$ by its trace and the second step follows from Eq.~\eqref{eq:cube_root_terminal_row_norm} and Eq.~\eqref{eq:cube_root_posterior_trace_bound}.
Define $\mu_X^G:=\mu_X(\cdot\mid G)$ and
$e_i(\rho):=\min_{\sigma\in\{-1,1\}}\rho\{y:S_{iy}\ne\sigma\}$
for a posterior law $\rho$.
Then $\E_Z[e_i(p_{Y\mid Z})]\le s_i^*C_*s_i$ and
$\E_Z[\KL(p_{Y\mid Z}\Vert\mu_Y)]=I(Y;Z)$.
Applying Markov's inequality to the divergence and the
$\mu_X^G$-averaged error bounds each failure probability by $1/4$.
Hence a single posterior $\rho$ satisfies
\[
 \KL(\rho\Vert\mu_Y)\le4I(Y;Z)+1,\qquad
 \sum_i\mu_X^G(i)e_i(\rho)\le4(d+1)/(16d)^2.
\]
Let $G':=\{i\in G:e_i(\rho)\le1/(4d)\}$.
Markov's inequality gives
$\mu_X^G(G\setminus G')\le16d(d+1)/(16d)^2=(d+1)/(16d)\le1/8$.
Choose a basis of at most $d$ rows from $G'$ and let $Y'$ be the
column set where all basis-row majority predictions are correct.
The union bound gives $\rho(Y')\ge3/4$.
Every row of $G'$ is a linear combination of the basis rows and is
therefore constant on $Y'$. Choose a constant-sign class $A\subseteq G'$
with at least half the $\mu_X^G$-mass of $G'$.
Then $A\times Y'$ is monochromatic.
For any event $E$ with $\alpha:=\rho(E)>0$ and
$\beta:=\mu_Y(E)\in(0,1)$, we have
\[
 \begin{aligned}
 \KL(\rho\Vert\mu_Y)
 &\ge\alpha\log\frac\alpha\beta+(1-\alpha)\log\frac{1-\alpha}{1-\beta}\\
 &=\alpha\log(1/\beta)+\alpha\log\alpha
 +(1-\alpha)\log(1-\alpha)-(1-\alpha)\log(1-\beta)\\
 &\ge\alpha\log(1/\beta)+\alpha\log\alpha+(1-\alpha)\log(1-\alpha)\\
 &\ge\alpha\log(1/\beta)-\log2,
 \end{aligned}
\]
where the first step follows from Lemma~\ref{lem:relative_entropy}\textup{(\ref{part:relative_entropy:data_processing})} applied to $\1_E$, the second step follows from expanding the logarithms, the third step follows from $-(1-\alpha)\log(1-\beta)\ge0$, and the fourth step follows from the binary entropy bound in Lemma~\ref{lem:relative_entropy}\textup{(\ref{part:relative_entropy:entropy})}.
The endpoint cases follow by continuity, with infinite divergence
if $\beta=0<\alpha$. Applying this bound to $E=Y'$ gives
$-\log\mu_Y(Y')\le4\KL(\rho\Vert\mu_Y)/3+4\log(2)/3$.
The joint information is $O(b\log^3(2n))$ by Eq.~\eqref{eq:cube_root_joint_information}, $I(Y;Z_j)\le b$, and the bound $m=O(\log^3 n)$.
The restrictions to $G$, $G'$ and $A$ lose only an absolute constant
factor of row mass. Adding the accumulated row log-likelihood bound
proves the asserted mass bound for $A\times Y'$.
\end{proof}

\subsection{Recovering monochromatic rectangles from recursive predictions}

To recover a monochromatic rectangle from the recursive predictions, we first bound the associated Gram expansion.

\begin{lemma}[Expansion by number of branchings]\label{lem:cube_root_cutoff}
Let $l\ge0$ be an integer and $N_0,\ldots,N_l$ positive semidefinite
matrices of the same finite size. Let $P,k\ge1$ and use $\circ$ for entrywise multiplication.
Suppose $N_i\preceq P N_0$ for every $i$ and
$N_{i+1}\preceq N_0+k N_i^{\circ2}+k^2 N_i^{\circ3}$ for $0\le i<l$.
Choose an integer $h\ge1$ with $8^h\ge P^{2l+1}$ and set
$t:=64k(2h+1)$. Then
\[
 N_l\preceq \exp_{\rm ent}(2t N_0),
\]
where the exponential is entrywise.
\end{lemma}
\begin{proof}
For $A\preceq B$ and $C\succeq0$, the matrix $(B-A)\circ C$ is
the principal submatrix of $(B-A)\otimes C$ indexed by the pairs
$(j,j)$. Thus $(B-A)\circ C\succeq0$, so $A\circ C\preceq B\circ C$.
Starting with $N_l$, expand each term as an ordered entrywise product
of factors $N_i$. A factor $N_0$ is terminal. The first nonterminal
factor $N_i$ is replaced by the recurrence and distributivity,
producing three terms: a factor $N_0$, two factors $N_{i-1}$ with
coefficient $k$, or three factors $N_{i-1}$ with coefficient $k^2$.
The new factors occupy the position of the replaced factor, and
expansion proceeds from left to right, completing each descendant
before the next sibling. Every replacement increases the sum in
positive semidefinite order by monotonicity of the entrywise product.

The expansion of a term ends when all factors are terminal or when
the associated expansion tree has $h$ binary or ternary branchings in total.
At that point at most $2l+1$ factors are nonterminal: the first
nonterminal vertex has at most $l$ ancestors, each with at most two
waiting siblings along the path. Replace each remaining factor
$N_i$, $i>0$, by $PN_0$. If the tree has $a$ binary and $b$ ternary
branchings, the number of leaves is $m:=1+a+2b$, and the coefficient
before these final replacements is $k^{m-1}$. Consequently
$m\le2h+1$, and a term stopped by the branching cutoff has $m\ge h+1$.

For fixed $m$, each ordered tree has at most $2m-1$ vertices.
The preorder sequence of child counts in $\{0,2,3\}$, padded with
zeros to length $2m-1$, determines the tree: decoding stops at the
first completed tree. Hence there are at most $3^{2m-1}\le16^m$
terms. The traversal and stopping rules determine the nonterminal
leaves. The total coefficient of $N_0^{\circ m}$ is therefore at most
$16^m k^{m-1}$ for $m\le h$ and $16^m k^{m-1}P^{2l+1}$ otherwise.
For $1\le m\le2h+1$,
\[
 \begin{aligned}
 \frac{(2t)^m}{m!}
 &=\frac{(128k)^m(2h+1)^m}{m!}
 \ge\frac{(128k)^m(2h+1)^m}{m^m}\\
 &\ge(128k)^m
 =16^m8^mk^m
 \ge16^m8^mk^{m-1},
 \end{aligned}
\]
where the first step follows from $t=64k(2h+1)$, the second step follows from $m!\le m^m$, the third step follows from $m\le2h+1$, the fourth step follows from $128=16\cdot8$, and the fifth step follows from $k\ge1$.
For $m>h$, the factor $8^m$ is at least $P^{2l+1}$, so the
coefficient of $N_0^{\circ m}$ in $\exp_{\rm ent}(2tN_0)$ dominates
the expansion coefficient. Every remaining term of the exponential
series is positive semidefinite, including the constant all-ones
matrix. Closure of the positive semidefinite cone under limits
proves the asserted inequality.
\end{proof}

We now combine this Gram expansion bound with the local prediction and transport estimates to obtain a monochromatic rectangle under an arbitrary product law.

\begin{lemma}[A monochromatic rectangle under a product law]\label{lem:cube_root_finish_rectangle}
For any product law on any finite total Boolean matrix of sufficiently
large real rank $n$ there is a monochromatic rectangle of log inverse
mass $O(n^{1/3}\log^7(2n))$.
\end{lemma}
\begin{proof}
Let $M$ be the given matrix. Restrict $M$ to the positive supports
of the given product law and identify identical rows and columns,
assigning each class the sum of its original probabilities.
The entries in a basis of the column space determine each row;
the entries in a basis of the row space determine each column.
Since the matrix is Boolean and has rank at most $n$, each reduced
index set has at most $2^n$ elements.
Every rectangle in the reduced matrix lifts to all original copies
with the same product mass.
Define $k:=10^4n^{1/3}$ and $S:=2M-\1$.
Applying Lemma~\ref{lem:cube_root_prep}\textup{(\ref{part:cube_root_prep:likelihood}), (\ref{part:cube_root_prep:evaluation}), (\ref{part:cube_root_prep:variance})} to each margin gives laws
$\mu_X,\mu_Y$. Use the singular coordinates of
Definition~\ref{def:cube_root_singular} under $\mu_X\otimes\mu_Y$,
where $d:=\rank_{\R}S\le n+1$ on the resulting supports.
The singular functions belong to the corresponding original coordinate
spans after restriction. Hence these functions satisfy the quadratic-variance assumption of
Lemma~\ref{lem:cube_root_uniform} with $V:=4n/k$, and the corresponding evaluation vectors have norm at most $n^{10}$.

After transposing if necessary, assume the margin supplied by
Lemma~\ref{lem:cube_root_uniform} is the row margin.
Define $s_x:=\Sigma u_x$, so $S(x,y)=s_x^*v_y$ and $\|s_x\|=1$.
Let $Q$ be the trace-one matrix from that lemma, set
$J:=\Sigma^{-1}Q\Sigma^{-1}$, and let
$W:=(I+J+\Sigma^{-2}/d)^{1/2}$.
Before deleting any anchors, $\E_{\mu_X}[s_xs_x^*]=\Sigma^2$. Hence
\[
 \begin{aligned}
 \E_{\mu_X}[\|Ws_x\|^2-1]
 &=\E_{\mu_X}[s_x^*(W^2-I)s_x]
 =\tr[(W^2-I)\E_{\mu_X}[s_xs_x^*]]
 =\tr[(W^2-I)\Sigma^2]\\
 &=\tr[J\Sigma^2]+\tr[I_d]/d
 =\tr[\Sigma^{-1}Q\Sigma]+\tr[I_d]/d
 =\tr[Q]+\tr[I_d]/d
 =2,
 \end{aligned}
\]
where the first step follows from $\|s_x\|=1$, the second step follows from the trace formula for a quadratic form, the third step follows from $\E_{\mu_X}[s_xs_x^*]=\Sigma^2$, the fourth step follows from the definition of $W$, the fifth step follows from the definition of $J$, the sixth step follows from cyclicity of trace, and the seventh step follows from $\tr[Q]=1$ and $\tr[I_d]=d$.
Markov's inequality gives $\mu_X\{x:\|Ws_x\|^2>17\}\le1/8$.
The set of anchors satisfying Lemma~\ref{lem:cube_root_uniform}
and $\|Ws_x\|\le\sqrt{17}$ has total mass at least
$3/4-1/8\ge1/2$. Condition the row law on this set and identify
identical sign rows in this set by summing the weights within each row class.
The column law and the singular coordinates remain unchanged.
All subsequent coefficient lists are indexed by the resulting row classes.

To apply Lemma~\ref{lem:cube_root_local}\textup{(\ref{part:cube_root_local:information}), (\ref{part:cube_root_local:covariance})}, consider its recursion with
$r:=n$ and the same $\Sigma$. Fix an anchor $x$ in the conditioned row support, write
$a_t:=(s_x-s_t)/2$, and set $Z:=F_1^{-1}$.
For each standard basis vector $e_i$, choose coefficients $c_{it}$
attaining the minimum defining $z^*F_1z$ at $z=Ze_i$.
Let $B$ have rows $(\sum_t c_{it}a_t)^*$, and define
$A_i:=\sum_t c_{it}a_ta_t^*$ and $E:=(Z-B)\Sigma^{-1}$.
Writing $z:=\tr[Z]$ gives
\begin{align}
 &\|ZW\|_{\HS}^2+k\sum_i\|WA_iW\|_{\HS}^2
       +n^{10}\|E\|_{\HS}^2 \notag \\*
 \le & ~ \|ZW\|_{\HS}^2+k\sum_i\|WA_iW\|_{\HS}^2
       +k^2\sum_i\|W^{\otimes3}\sum_t c_{it}a_t^{\otimes3}\|^2
       +n^{10}\|E\|_{\HS}^2 \notag \\*
= & ~ \sum_i(Ze_i)^*F_1(Ze_i)
       =\tr[ZF_1Z]
       =\tr[Z]
       =z,\label{eq:cube_root_anchor_quadratic_form}
\end{align}
where the first step follows from nonnegativity of the cubic tensor terms, the second step follows from the minimizing choice of each coefficient list $(c_{it})_t$, the third step follows from the trace formula in the standard basis, the fourth step follows from $Z=F_1^{-1}$, and the fifth step follows from the definition of $z$.
Independently,
\[
 \|Z-B\|_*=\|E\Sigma\|_*
 \le\|E\|_{\HS}\|\Sigma\|_{\HS}
 =\|E\|_{\HS},
\]
where the first step follows from $E=(Z-B)\Sigma^{-1}$, the second step follows from the nuclear-norm product bound, and the third step follows from $\|\Sigma\|_{\HS}=1$. We have
\begin{align}
 \|B\|_{\HS}^2&\le4z,\label{eq:cube_root_anchor_hs_bound}\\*
 \|B\Sigma^{-1/2}\|_{\HS}^2&\le2\sqrt d z+2\|E\|_{\HS}^2,\label{eq:cube_root_anchor_weighted_hs_bound}
\end{align}
by $\Sigma^{-1}\preceq\sqrt d W$.
Here $\Sigma^{-2}\preceq dW^2$ by the definition of $W$, and inverse
order applied in
\[
 A^{1/2}=\pi^{-1}\int_0^\infty t^{-1/2}A(A+tI)^{-1}\,\d t
\]
shows that the square root preserves order. The integral identity
for $A\succeq0$ follows by diagonalization.
We also have
\begin{equation}\label{eq:cube_root_anchor_trace_bound}
 \sum_i\tr[A_iJA_i]
 \le\sum_i\tr[A_iW^2A_i]
 =\sum_i\|WA_i\|_{\HS}^2\le\sum_i\|WA_iW\|_{\HS}^2
 \le z/k,
\end{equation}
where the first step follows from $J\preceq W^2$, the second step follows from symmetry of $A_i$ and the definition of the Hilbert--Schmidt norm, the third step follows from $I\preceq W^2$, and the fourth step follows from Eq.~\eqref{eq:cube_root_anchor_quadratic_form}.
Assign coefficient zero to every discarded row in each list.
At the fixed anchor $x$, we first obtain
\begin{equation}\label{eq:cube_root_anchor_triangle_bound}
 z^2=\|Z\|_*^2
 \le(\|B\|_*+\|Z-B\|_*)^2
 \le(\|B\|_*+\|E\|_{\HS})^2\le2\|B\|_*^2+2\|E\|_{\HS}^2,
\end{equation}
where the first step follows from $Z\succeq0$ and $z=\tr[Z]$, the second step follows from the triangle inequality, the third step follows from $\|Z-B\|_*\le\|E\|_{\HS}$, and the fourth step follows from $(a+b)^2\le2a^2+2b^2$.
For the nuclear norm of $B$, we have
\begin{align}
 \|B\|_*^2
 &\le 10^5(V\|B\|_{\HS}^2+\|B\Sigma^{-1/2}\|_{\HS}^2+d\sum_i\tr[A_iJA_i]) \notag \\*
 &\le 10^5(4Vz+2\sqrt{d}z+2\|E\|_{\HS}^2+dz/k)
 \le 10^5(4V+2\sqrt{d}+2+d/k)z,\label{eq:cube_root_anchor_nuclear_bound}
\end{align}
where the first step follows from Eq.~\eqref{eq:cube_root_all} of Lemma~\ref{lem:cube_root_uniform} in the original prepared coordinates. The second step follows from Eq.~\eqref{eq:cube_root_anchor_hs_bound}, Eq.~\eqref{eq:cube_root_anchor_weighted_hs_bound}, and Eq.~\eqref{eq:cube_root_anchor_trace_bound}. The third step follows from Eq.~\eqref{eq:cube_root_anchor_residual_bound} below.

For the residual $E=(Z-B)\Sigma^{-1}$, the sum of the minimizing quadratic forms gives
\begin{equation}\label{eq:cube_root_anchor_residual_bound}
 \|E\|_{\HS}^2\le n^{-10}z\le z,
\end{equation}
where the first step follows from nonnegativity of the other terms in the sum of the minimizing quadratic forms, and the second step follows from $n\ge1$.

In Eq.~\eqref{eq:cube_root_anchor_triangle_bound}, we bound $\|B\|_*^2$ using Eq.~\eqref{eq:cube_root_anchor_nuclear_bound} and $\|E\|_{\HS}^2$ using Eq.~\eqref{eq:cube_root_anchor_residual_bound}. This gives
 \begin{align*}
 z^2\le & ~ 2\|B\|_*^2+2\|E\|_{\HS}^2\le 2\cdot10^5(4V+2\sqrt{d}+2+d/k)z+2z \\
 = & ~2\cdot10^5(16n/k+2\sqrt{d}+2+d/k)z+2z,
 \end{align*}
where the first step follows from Eq.~\eqref{eq:cube_root_anchor_triangle_bound}, the second step follows from Eq.~\eqref{eq:cube_root_anchor_nuclear_bound} and Eq.~\eqref{eq:cube_root_anchor_residual_bound}, and the third step follows from $V=4n/k$.
Since $z>0$, $k\le\sqrt n$ for large $n$ and $d\le n+1$, this gives
$z\le10^8 n/k$ as required.

Lemma~\ref{lem:cube_root_local}\textup{(\ref{part:cube_root_local:information}), (\ref{part:cube_root_local:covariance})} gives an observation at depth
$l:=j_*=O(\log n)$. Refine it by also revealing $s_x^*v$.
The refined observation has information $O(k\log^3(2n))$, and its
averaged posterior covariance $C_x$ of $v$ satisfies
\begin{equation}\label{eq:cube_root_refined_covariance}
 F_l^{-1/2}C_xF_l^{-1/2}\preceq 4n^{-10}I,\qquad C_xs_x=0.
\end{equation}
The extra sign contributes at most $\log2$ nats. Conditional on the
refined observation, $s_x^*v$ is fixed, so multiplication by this sign
does not change covariance; averaged covariance decreases under refinement.

For each anchor $x$ in the conditioned row support, define $N_j:=[a_i^*F_ja_h]_{ih}$.
For arbitrary coefficients $(c_i)$, evaluate the minimum defining
$z^*F_{j+1}z$ at $z=\sum_i c_i a_i$ using that coefficient list.
The residual is zero, and the squared tensor norms are the quadratic
forms of $N_j^{\circ2}$ and $N_j^{\circ3}$. Therefore
\[
 N_{j+1}\preceq N_0+kN_j^{\circ2}+k^2N_j^{\circ3}.
\]
At every depth,
\[
 \begin{aligned}
 F_j&\preceq W^2+n^{10}\Sigma^{-2}
 \preceq(1+dn^{10})W^2
 \preceq(1+(n+1)n^{10})W^2
 \preceq n^{12}W^2,
 \end{aligned}
\]
where the first step follows from choosing $c_t=0$ in the minimum for $j\ge1$ and from $F_0=W^2$ for $j=0$, the second step follows from $\Sigma^{-2}\preceq dW^2$, the third step follows from $d\le n+1$, and the fourth step follows from $1+(n+1)n^{10}\le n^{12}$ for sufficiently large $n$.
Hence $N_j\preceq P N_0$ with $P:=n^{12}$. This uniform
bound also holds when the differences are linearly dependent.
Define
\[
 h:=\lceil(2l+1)\log P/\log8\rceil,\qquad
 t:=64k(2h+1)=O(k\log^2(2n)).
\]
For large $n$ this common scale is between one and $n$.
Lemma~\ref{lem:cube_root_cutoff} gives $N_l\preceq\exp_{\rm ent}(2tN_0)$.
Define $g_i:=\exp(-t\|Wa_i\|^2)$.
Conjugating the inequality by $\operatorname{diag}(g_i)$ gives on the
right the Gram matrix of $\xi_t(Ws_i/2)$, since
$a_i-a_h=(s_h-s_i)/2$.
The Gram inequality defines a contraction $\mathcal T$ satisfying
$\mathcal T\xi_t(Ws_i/2)=g_iF_l^{1/2}a_i$: it bounds every squared
norm of a linear combination of these images by the squared norm
of the corresponding feature-vector combination.
Extend $\mathcal T$ by zero on the orthogonal complement of the
feature-vector span. Then
$\mathcal T^*(-2F_l^{-1/2}C_x^{1/2})$ satisfies the interpolation
constraints for $J_{x,t}C_x^{1/2}$ in
Eq.~\eqref{eq:cube_root_interpolation}, because its evaluation at row $i$ is
\[
 -2g_i a_i^*C_x^{1/2}=g_i s_i^*C_x^{1/2},
\]
since $a_i=(s_x-s_i)/2$ and $C_xs_x=0$ by Eq.~\eqref{eq:cube_root_refined_covariance}. Therefore
\[
 \begin{aligned}
 \|J_{x,t}C_x^{1/2}\|_{\HS}
 &\le2\|\mathcal T^*F_l^{-1/2}C_x^{1/2}\|_{\HS}
 \le2\|F_l^{-1/2}C_x^{1/2}\|_{\HS}\\
 &=2\sqrt{\tr[F_l^{-1/2}C_xF_l^{-1/2}]}
 \le4\sqrt d\,n^{-5},
 \end{aligned}
\]
where the first step follows from the minimum-norm property of $J_{x,t}$ and the feasible interpolant above, the second step follows from $\|\mathcal T\|_{\op}\le1$, the third step follows from the definition of the Hilbert--Schmidt norm, and the fourth step follows by taking the trace of the matrix bound in Eq.~\eqref{eq:cube_root_refined_covariance}.
Lemma~\ref{lem:cube_root_transport}, with $C:=\sqrt{17}$,
$t=O(k\log^2(2n))$ and $b=O(k\log^3(2n))$, gives a rectangle
whose log inverse mass under the product law after preparation and row conditioning is at most
\[
 O(1+t\log^5(2n)+b\log^3(2n))=O(n^{1/3}\log^7(2n)).
\]
If a probability law has density at most $e^a$ relative to the original
law, a rectangle of mass $e^{-b}$ under this probability law has original mass at least
$e^{-a-b}$. The two log-likelihood bounds from Lemma~\ref{lem:cube_root_prep}\textup{(\ref{part:cube_root_prep:likelihood})} add, and
conditioning on the anchor set of mass at least $1/2$ contributes at most $\log2$.
Thus transferring the rectangle to the original product law increases
its log inverse mass by $O(1+k\log(2n))$, proving the lemma.
\end{proof}

\subsection{Putting it all together}

It remains to convert the rectangle bound into a communication protocol. Each phase reduces the rank on every transcript, and we bound the total cost by summing over the phases.

\begin{proof}[Proof of Theorem~\ref{thm:cube_root_communication}]
By Lemma~\ref{lem:cube_root_finish_rectangle}, the required rectangle
exists for every sufficiently large rank. For bounded rank $r$, projection
onto $r$ linearly independent coordinates distinguishes all row types,
so there are at most $2^r$ distinct rows. A row class of maximum marginal
mass, together with the more frequent value of its common row under the
column law, gives a monochromatic rectangle of mass at least $2^{-r-1}$.
Thus, after increasing an absolute constant $C_0$, every rank-$s$
Boolean matrix admits a monochromatic rectangle of mass at least
$e^{-h_s}$ under every product law, where
\[
 h_s:=C_0s^{1/3}\log^7(2s)\qquad(s\ge1).
\]

For the communication bound, consider a phase starting with a matrix
of rank $s\ge2$. Identify identical rows and identical columns.
Projection onto $s$ independent coordinates distinguishes the row
classes; projection onto $s$ independent coordinates of the column
space distinguishes the column classes. The resulting matrix has at
most $2^s$ rows and $2^s$ columns.
While the residual rank $u$ exceeds $3s/4$, apply the rectangle estimate
to the uniform law on the residual matrix. Since $u\le s$, the resulting
monochromatic rectangle has relative size at least $e^{-h_s}$.
In a rank factorization of the residual matrix, let $a$ and $b$ be the
dimensions spanned by the row and column vectors of this rectangle.
The restricted bilinear pairing has rank at most one. Its kernel on
the row span has dimension at least $a-1$ and lies in the orthogonal
complement of the column span in $\R^u$. Hence
$a-1\le u-b$. Consequently,
\[
 \min\{a,b\}\le\frac{a+b}{2}
 \le\frac{u+1}{2}
 \le\frac{s+1}{2}
 \le\frac{3s}{4},
\]
where the first step follows from the fact that the minimum does not exceed the arithmetic mean, the second step follows from $a+b\le u+1$, the third step follows from $u\le s$, and the fourth step follows from $s\ge2$.
Remove the full row strip or full column strip corresponding to the
smaller span. This strip has rank at most $3s/4$ and contains at least
an $e^{-h_s}$ fraction of the residual entries.
If $m_t$ is the number of entries after $t$ removals, each removal gives
$m_{t+1}\le(1-e^{-h_s})m_t$. Therefore
 \begin{align*}
 m_t \le m_0(1-e^{-h_s})^t
 \le2^{2s}(1-e^{-h_s})^t \le2^{2s}\exp(-te^{-h_s})
 =\exp(2s\log2-te^{-h_s}),
 \end{align*}
where the first step follows by iterating the one-removal bound, the second step follows from $m_0\le2^{2s}$, the third step follows from $1-x\le e^{-x}$, and the fourth step follows from $2^{2s}=\exp(2s\log2)$.
Consequently, the procedure terminates after at most
\[
 N_s:=\lceil(2s\log2+1)e^{h_s}\rceil
\]
removals, with an empty residual matrix or one of rank at most $3s/4$.

Both parties compute the fixed removal schedule from the current
matrix. Each party sends the first removal index of the input row or
column, respectively, using a distinguished symbol for an input that
survives every removal. The smaller index identifies a removed strip.
If the row index occurs first, the row belongs to the removed row set
and the column survived until that step, so the input belongs to the
corresponding strip. The column case is symmetric. Two distinguished
symbols identify the final residual matrix. Thus every transcript reduces the problem to a matrix of rank at most $3s/4$.
The number of possible messages for each party satisfies
\[
 N_s+1=\lceil(2s\log2+1)e^{h_s}\rceil+1
 \le(2s\log2+1)e^{h_s}+2
 \le(2s\log2+3)e^{h_s},
\]
where the first step follows from the definition of $N_s$, the second step follows from $\lceil x\rceil\le x+1$, and the third step follows from $e^{h_s}\ge1$.
The communication cost in bits is therefore at most
\[
 \begin{aligned}
 2\lceil\log_2(N_s+1)\rceil
 &\le2+2\log_2(N_s+1)
 \le2+2\log_2((2s\log2+3)e^{h_s})\\
 &=2+2h_s/\log2+2\log_2(2s\log2+3)\\
 &=O(h_s+\log(2s))
 =O(h_s)
 =O(s^{1/3}\log^7(2s)),
 \end{aligned}
\]
where the first step follows from $\lceil x\rceil\le x+1$, the second step follows from the message-count bound, the third step follows from the product rule for logarithms, the fourth step follows from $\log_2(2s\log2+3)=O(\log(2s))$, the fifth step follows from $\log(2s)=O(h_s)$, and the sixth step follows from the definition of $h_s$.
Duplicate rows and columns are identified locally at the start of each subsequent phase.

Let $T(s)$ be the worst-case cost of this recursive protocol on
matrices of rank at most $s$. For bounded rank the cost is $O(1)$:
one party sends the row type and the other returns the output bit.
The phase construction gives
\[
 T(s)\le T(\lfloor\frac{3s}{4}\rfloor)
       +O(s^{1/3}\log^7(2s)).
\]
Let $s_j$ be the rank at the start of phase $j$, and let $J$ be the
number of phases before the rank reaches the fixed terminal range.
The rank reduction gives $s_j\le(3/4)^jr$. For an absolute constant $C_1$,
\[
 \begin{aligned}
 \Dcc(M)&\le T(r)
 \le O(1)+C_1\sum_{j=0}^{J-1}s_j^{1/3}\log^7(2s_j)\\
 &\le O(1)+C_1\log^7(2r)\sum_{j=0}^{J-1}s_j^{1/3}
 \le O(1)+C_1r^{1/3}\log^7(2r)\sum_{j=0}^{J-1}(3/4)^{j/3}\\
 &\le O(1)+C_1r^{1/3}\log^7(2r)\sum_{j\ge0}(3/4)^{j/3}
 =O(r^{1/3}\log^7(2r)),
 \end{aligned}
\]
where the first step follows from the definition of deterministic communication complexity, the second step follows by iterating the cost recurrence along the protocol phases, the third step follows from $s_j\le r$, the fourth step follows from $s_j\le(3/4)^jr$, the fifth step follows from nonnegativity of the summands, and the sixth step follows from convergence of the geometric series.
Thus $\Dcc(M)\le C_2r^{1/3}\log^7(2r)$ for an absolute constant $C_2>0$.
Taking $C:=\max\{C_0,C_2\}$ establishes both the monochromatic rectangle bound and the deterministic communication bound.
\end{proof}